\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{mathrsfs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.5\linespacing\@plus.7\linespacing}{.5\linespacing}%
  {\normalfont\bfseries}}
\makeatother

\newcommand{\PowFin}{\mathrm{Pow}_{\mathrm{fin}}}
\newcommand{\MSet}{\mathrm{MSet}}
\newcommand{\Bool}{\mathrm{Bool}}

\newcommand{\supp}{\mathrm{supp}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\Mon}{\mathrm{Mon}}

\title[Equivariant Quantifier Families over Chains and MV-Algebras]
{Equivariant Quantifier Families over Chains and MV-Algebras: Ideals, Frames, and Threshold Classifications}
\author{Yuri Ximenes Lecca}
\thanks{Formerly publishing as Yuri Ximenes Martins.}
\address{Lemma Group, Brazil}
\email{ximenesyuri@gmx.ie}

\author{Willian Goulart Gomes Velasco}
\address{UTFPR, Curitiba, Brazil}
\email{willianvelasco@utfpr.edu.br}


\begin{document}

\begin{abstract}
We study multiset-based quantifiers: operations combining a finitely supported
multiset of truth values over a bounded chain into one truth value, subject to
coefficientwise monotonicity and truth-value equivariance. Retaining
multiplicities (rather than only supports) captures cardinality thresholds and
order statistics, while the support-invariant quotient recovers the
column-based theory. We treat the lattice and Łukasiewicz laws.

Over the Boolean chain, admissible quantifiers are variable thresholds. Over
finite chains, the lattice law yields classification by nested threshold
families. Over the unit interval, we obtain an extraction and reconstruction
parametrization by closed admissible sets. Under the Łukasiewicz law,
quantifiers are truncation-open up-sets, containing the order statistics but no
non-degenerate subnormalized weighted averages. Value-monotone Łukasiewicz
quantifiers are characterized by a dominance up-set condition. The
MV-algebraic core gives factorisation through every ideal quotient,
coordinatewise decomposition on direct products, and classification on finite
MV-algebras via shift-saturated up-sets. The unit-interval theorem extends to
complete MV-chains without jumps from below. Subdirect representation yields
semisimple, Boolean-algebra, and prime-spectrum descriptions, and over $[0,1]$
the admissible Łukasiewicz quantifiers form a frame isomorphic to that of
truncation-open up-sets.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}

This paper belongs to the theory of \emph{generalized quantifiers} in the
sense of Mostowski and Lindstr\"om, read in a multiset-based algebraic setting:
we ask which substitution-stable operations combine a family of predicates
(equivalently, the degrees of satisfaction of a family of statements) into a
single degree, subject to a short list of compatibility axioms. The existential
quantifier is the top of the lattice class and the constant zero quantifier is
its bottom, while the classical universal quantifier is a co-quantifier for the strict
law (Remark~\ref{rem:dual}). Cardinality-sensitive quantifiers, order
statistics, and the aggregation operators of fuzzy logic are guiding examples.
The purpose of the paper is to classify them by a single scheme intrinsic to the
truth-value algebra and to isolate the algebraic content of this classification.

Concretely, let $\Omega$ be a bounded chain of truth values and let
$\MSet(\Omega)$ be the set of finitely supported multisets over $\Omega$. A
\emph{quantifier} in the sense of this paper is a map
$\varphi:\MSet(\Omega)\to\Omega$. We impose two axioms: multiset
monotonicity $(\mathrm{Mon})$, and a \emph{truth-value equivariance law}
$(\mathrm{Frob}_\circ)$, $\varphi(\mu\circ q)=\varphi(\mu)\circ q$, for a fixed
truth-value law $\circ$. We treat $\circ=\wedge$ and the \L{}ukasiewicz product
$\odot$ (the ordinary product is mentioned only when comparing with positive
homogeneity). The extremal members of the lattice class are the existential
quantifier $\exists$ and the bottom $\varphi\equiv0$. The universal quantifier
$\forall$ fails the strict $\wedge$-equivariance law at the empty family and is
a co-quantifier (Remark~\ref{rem:dual}).

The discrete theory of generalized quantifiers of Mostowski and Lindstr\"om
\cite{Mostowski,Lindstrom} is the classical backdrop. Collapsing multiplicities
gives the support-invariant, column-based reading (its elementary relation to
the multiset theory is established in \S\ref{sec:multiset}). The multiset
reading retains the multiplicities needed for cardinality thresholds and order
statistics, whereas the classifications below are intrinsic to the truth-value
algebra.

\subsection{Main results}

\begin{itemize}
\item \textbf{Bool (Theorem~\ref{thm:bool}).} Over $\Bool$ the monotone
$\wedge$-equivariant quantifiers are exactly the variable thresholds
$\varphi(m_0,m_1)=[m_1\ge k(m_0)]$ with $k$ non-increasing. Constant $k$
recovers cardinality thresholds, and majority fails monotonicity for the
inclusion order (Remark~\ref{rem:orders}).

\item \textbf{Chains (Theorem~\ref{thm:chain}).} Over a finite chain, for the
lattice law, the quantifiers are classified by nested threshold families. Over
$[0,1]$ this gives an extraction--reconstruction (image) parametrization by
closed admissible sets, not a classification by conditions on the
thresholds alone (\S\ref{sec:interval}).

\item \textbf{\L{}ukasiewicz case (Theorem~\ref{thm:luk}).} Over $[0,1]$ with
$\odot$, the quantifiers are exactly the truncation-open up-sets $E$. The order
statistics are explicit instances (Corollary~\ref{cor:luk-ex}), but their
non-degenerate subnormalized weighted averages are not. More precisely, on a
fixed-cardinality layer, if a subnormalized weighted ordered statistic $C_w$
with $w_i\ge0$, $\sum_iw_i\le1$, and $w\ne0$ agrees with a global quantifier in
the class, then $w=e_j$ (Proposition~\ref{prop:nochoquet}). In particular,
among value-monotone symmetric Choquet integrals only the order statistics are
compatible. The full class is strictly larger
(Example~\ref{ex:notvaluemonotone}). The value-monotone subclass is exactly
given by the additional dominance up-set condition on every layer
(Corollary~\ref{cor:valuemon-luk}).

\item \textbf{MV-algebras (Theorems~\ref{thm:mvchain},
\ref{thm:finite-mvchain}, \ref{thm:factideal},
\ref{thm:product-mv}, and Corollaries~\ref{cor:finite-mv},
\ref{cor:valuemon-finite-mv}, \ref{cor:boolean-mv}).} Value-monotone
quantifiers on an arbitrary MV-algebra factor through every ideal quotient and
decompose coordinatewise on direct products. Finite MV-chains are classified
by shift-saturated up-sets together with a least-positive-element shift, and
finite MV-algebras are classified coordinatewise. The value-monotone subclass
on finite MV-algebras is characterized by the dominance up-set condition on
the factors. The
unit-interval \L{}ukasiewicz theorem transfers by the same proof to complete
MV-chains without jumps from below. The semisimple and prime-spectrum
descriptions follow from subdirect representation, and in the Boolean case this
yields a threshold compatibility inequality.

\item \textbf{Frame formulation (Theorem~\ref{thm:qframe}).} Over $[0,1]$, the
admissible \L{}ukasiewicz quantifiers form a frame isomorphic to the frame of
truncation-open up-sets. The inverse formulas are recorded in
Remark~\ref{rem:logic-complete}, and the basic quantifiers generate the class
under joins (Corollary~\ref{cor:basic}). The finite-chain analogue is recorded
separately in Proposition~\ref{prop:qframe-wedge}.
\end{itemize}

\subsection{Status of the results and relation to existing work}
\label{subsec:what-is-new}
\label{subsec:positioning}

The main new algebraic contributions are the factorisation through every
ideal quotient (Theorem~\ref{thm:factideal}), the finite MV-chain
classification (Theorem~\ref{thm:finite-mvchain}), and the Łukasiewicz
classification together with the exclusion of non-degenerate subnormalized
weighted averages (in particular symmetric Choquet integrals) and the
value-monotone criterion (Theorems~\ref{thm:luk},
Proposition~\ref{prop:nochoquet}, and Corollary~\ref{cor:valuemon-luk}). The
Boolean and finite-chain forms provide finite-dimensional models, and the
transfer to complete no-jump MV-chains (Theorem~\ref{thm:mvchain}) is a direct
order-theoretic generalization. The interval result
(Proposition~\ref{prop:interval}) is an extraction--reconstruction (image)
parametrization by closed admissible sets, not a classification by conditions
on the thresholds alone. The level-set, semisimple, prime-spectrum, and frame
descriptions record standard consequences of subdirect representation and of
the Łukasiewicz bijection.

The algebraic axioms are multiset monotonicity and truth-value equivariance, not
the representation-theoretic axioms of aggregation theory. The Boolean and
finite-chain normal forms are multiset analogues of threshold and
order-statistic representations
\cite{Yager,Sugeno,FMR,GMMP,BPC,Grabisch2009,Beliakov2016}, but their
multiset-inclusion order differs from the coordinatewise order used there (see
Remark~\ref{rem:orders}). The support quotient
(Proposition~\ref{prop:support}) records the precise relation to the classical
support-based theory of generalized quantifiers \cite{Mostowski,Lindstrom}.
Thus the connection with the Mostowski--Lindstr\"om theory is restricted to
this support-invariant column quotient, whereas the main results concern the
multiset refinement with its additional coefficientwise and equivariance data.
Order statistics as Sugeno or Choquet integrals are classical
\cite{Sugeno,FMR,GMMP,BPC,Grabisch2009,Beliakov2016}. The semisimple,
Boolean, and prime-spectrum descriptions follow from the standard subdirect
representation of MV-algebras \cite{CDM,Chang,Mundici,Mundici2011}.
Throughout, ``truth-value equivariance'' denotes the law $(\Frob_\circ)$,
while ``Frobenius'' is reserved for the $\wedge$ case.

\subsection{Organisation}

Section~\ref{sec:prelim} fixes notation and states the compatibility
conditions. Sections~\ref{sec:bool}--\ref{sec:interval} prove the
variable-threshold and nested-threshold results. Section~\ref{sec:luk} treats
the \L{}ukasiewicz case, Section~\ref{sec:mv} develops the MV-algebraic core,
and Section~\ref{sec:logic} gives the frame formulation.
Section~\ref{sec:discussion} summarises the contribution and open problems.
Appendix~\ref{sec:notation} is the notation index.

\section{Preliminaries}\label{sec:prelim}

Let $\Omega$ be a bounded chain of truth values (the Boolean chain $\Bool$, a
finite \L{}ukasiewicz chain, or the unit interval), and let
$\MSet(\Omega)$ be the set of finitely supported functions $\Omega\to\mathbb
N$, the \emph{multisets} of truth values. A \emph{quantifier} is any map
$\varphi:\MSet(\Omega)\to\Omega$. This is the aggregation primitive of the
paper, and the paper classifies such maps subject to the two axioms of
\S\ref{sec:compat}. The support-invariant,
column-based reading on finite subsets of $\Omega$ rather than multisets is
related to the multiset theory in \S\ref{sec:multiset}. The word ``families''
in the title is inherited from the original column-based presentation, whereas
in the multiset formulation the basic object is a single quantifier
$\varphi:\MSet(\Omega)\to\Omega$, applied to the multiset of values of an
indexed family of predicates.

The coefficientwise order $\mu\le\nu$ is the multiset-inclusion order: it
compares multiplicities entry by entry and is distinct from the
fixed-cardinality dominance order below. A complete notation index is given in
Appendix~\ref{sec:notation}.

The following table summarises the basic notation used throughout the paper.

\begin{center}
\small
\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{|l|l|}
\hline
\textbf{Notation} & \textbf{Meaning}\\
\hline
$\MSet(\Omega)$, $\MSet_n(\Omega)$ & finitely supported multisets (layer of cardinality $n$)\\
\hline
$\mu\le\nu$ & coefficientwise (multiset inclusion) order\\
\hline
$\mu\le_{\mathrm{dom}}\nu$ & dominance (pairing) order, fixed cardinality\\
\hline
$\mathbf 0_n$ & all-zero multiset of cardinality $n$ (omit $n$ when clear)\\
\hline
$\delta_x$ & one-element multiset at $x$\\
\hline
$T_a\mu$ & truncation shift: $\mu\odot(1-a)$ on $[0,1]$, $\mu\odot\neg a$ on an MV-algebra\\
\hline
$[P]\in\Bool$ & indicator of a condition $P$\\
\hline
\end{tabular}
\end{center}

\subsection{Compatibility conditions}\label{sec:compat}

Let $\Omega$ be a partially ordered set of truth values carrying a binary
operation $\circ$ (one of $\wedge$, the \L{}ukasiewicz product $\odot$, or the
ordinary product $\cdot$, the last retained only for comparison with
positive homogeneity and not classified in this paper). For a multiset $\mu$ of truth values and a truth
value $q$ we write $\mu\circ q$ for the multiset given by acting by
$\circ$ on each entry, $(\mu\circ q)(s)=\sum_{x:\,x\circ q=s}\mu(x)$. For a
finite column $T\subseteq\Omega$ we write $T\circ q=\{s\circ q:s\in T\}$.
For a quantifier $\varphi$ we consider the following properties.

\begin{definition}\label{def:frob}
\emph{(Truth-value equivariance).} $\varphi$ satisfies $(\Frob_\circ)$ if, for every
quantifier input $\mu\in\MSet(\Omega)$ and every truth value $q$,
\[
\varphi(\mu\circ q)=\varphi(\mu)\circ q .
\]
In the column, set-based reading (used only for the support-invariant quotient
of Proposition~\ref{prop:support}) the input is a finite column
$T\subseteq\Omega$ and the law reads
$\varphi(T\circ q)=\varphi(T)\circ q$, tested with $q$ ranging over
$\Omega$. The label $(\Frob_\circ)$ is retained for continuity
with the categorical literature. Only the $\wedge$ case is the Frobenius
reciprocity law, the other two cases being $\odot$- and $\cdot$-equivariance
(positive homogeneity).
\end{definition}

\begin{remark}\label{rem:dual}
The law $(\Frob_\circ)$ is \emph{strict}. The ordinary universal quantifier
$\forall$ (with value $\top$ at the empty column) fails it:
$\forall(\varnothing)=\top\ne q=\forall(\varnothing)\wedge q$ for $q\ne\top$.
It satisfies only the projected law
$(\mathrm{coFrob}_\wedge)$, $\varphi(\mu\wedge q)\wedge q=\varphi(\mu)\wedge q$,
which we mention only for comparison. Its normalized version $\forall'$,
defined on multisets by
\[
\forall'(\mu)=
\begin{cases}
\bigwedge_{x\in\supp(\mu)}x, & \text{if \(\mu\) has a nonzero entry},\\
0, & \text{otherwise},
\end{cases}
\]
satisfies the strict law but fails $(\Mon)$: adding a $0$ to a family of $1$'s
changes the value from $1$ to $0$. On $\Bool$ this is the usual normalized
universal quantifier. The strict law is the multiset constant-predicate
Frobenius law. It is what forces $k_a\ge1$ and makes the extraction formulas
invertible, so we classify strict quantifiers and keep the projected law only
as a comparison.
\end{remark}

\begin{definition}\label{def:mon}
\emph{(Monotonicity).} A multiset-based quantifier $\varphi:\MSet(\Omega)\to
\Omega$ satisfies $(\Mon)$ if $\mu\le\nu$ (coefficientwise) implies
$\varphi(\mu)\le\varphi(\nu)$. A column-based quantifier
$\varphi:\PowFin(\Omega)\to\Omega$ (where
$\PowFin(\Omega)$ denotes the set of finite subsets of $\Omega$)
satisfies $(\Mon)$ if $T\subseteq T'$ implies
$\varphi(T)\le\varphi(T')$. The coefficientwise order is multiset inclusion:
$\mu\le\nu$ means that the family coded by $\mu$ is a subfamily of that coded
by $\nu$ (one adds predicates). Thus $(\Mon)$ is monotonicity under
\emph{adding statements}, the order relevant to existential and
cardinality-threshold quantifiers. It is \emph{not} the coordinatewise order of
aggregation theory, in which one raises individual degrees (see
Remark~\ref{rem:orders}).
\end{definition}

\begin{definition}[Layer families]\label{def:family}
Recall that $\MSet_0(\Omega)=\{\varnothing\}$ is the layer consisting of the
empty multiset. A \emph{layer family} is a sequence $(\varphi_n)_{n\ge0}$ of maps
$\varphi_n:\MSet_n(\Omega)\to\Omega$. A global quantifier
$\varphi:\MSet(\Omega)\to\Omega$ induces the family
$\varphi_n:=\varphi|_{\MSet_n(\Omega)}$. Conversely, a layerwise operator
defined on $\MSet_n(\Omega)$ is \emph{compatible} with a global quantifier
$\varphi$ if it agrees with $\varphi$ on that layer. Statements about layerwise operators (such as OWA or Choquet functionals) are
statements about such families, while statements about $(\Mon)$ and
$(\Frob_\circ)$ without a subscript concern global quantifiers.
\end{definition}

\begin{remark}[The two orders]\label{rem:orders}
The coefficientwise order of $(\Mon)$ (multiset inclusion: adding statements)
is distinct from the \emph{dominance} (weakening) order
$\mu\le_{\mathrm{dom}}\nu$, defined by pairing entries as in
Definition~\ref{def:valuemon}. On a chain and for equal cardinality,
$\mu\le_{\mathrm{dom}}\nu$ iff $\mu([a,1])\le\nu([a,1])$ for every $a$, i.e.\
$\nu$ is obtained from $\mu$ by raising some truth values. This is the
coordinatewise order of the aggregation literature after sorting. Weakening a
predicate replaces a $1$ by a $0$ and is neither an increase nor a decrease
for coefficientwise order, so monotonicity in the aggregation sense does not
imply $(\Mon)$ (e.g.\ majority on a fixed arity, compare
Corollary~\ref{cor:bool}). The paper develops the inclusion-order theory,
which is the order relevant to ``at least $k$'' and to the up-set reading of
\S\ref{sec:luk}.
\end{remark}

\begin{definition}[Value-monotonicity]\label{def:valuemon}
For $\mu,\nu\in\MSet_n(\Omega)$ write $\mu\le_{\mathrm{dom}}\nu$ if the entries
of $\mu$ and $\nu$ can be paired so that each entry of $\mu$ is below the
corresponding entry of $\nu$ in the order of $\Omega$. On a chain this is the
dominance order of Remark~\ref{rem:orders}. A quantifier
$\varphi:\MSet(\Omega)\to\Omega$ is \emph{value-monotone} (or
\emph{dominance-monotone}) if, for every $n$ and all
$\mu,\nu\in\MSet_n(\Omega)$, the relation $\mu\le_{\mathrm{dom}}\nu$ implies
$\varphi(\mu)\le\varphi(\nu)$.
\end{definition}

Value-monotonicity is the order of the aggregation literature. It is \emph{not}
a consequence of $(\Frob_\circ)+(\Mon)$ in general
(Example~\ref{ex:notvaluemonotone} below). The chain classifications of
\S\S\ref{sec:bool}--\ref{sec:luk} and the Choquet nonexistence statement
(Proposition~\ref{prop:nochoquet}) do not assume it. The ideal-factorisation
theorem and the dominance criteria below are stated for the value-monotone
class.

The law $(\Frob_\circ)$ is truth-value equivariance, not substitution-stability
of a generalized quantifier: substitution-stability is automatic for
multiset-based quantifiers (Proposition~\ref{prop:nat}), whereas
$(\Frob_\circ)$ is an additional compatibility with the truth-value algebra.
For $\circ=\wedge$ it is the constant-predicate case of the categorical
Frobenius law $\exists_\pi(p\wedge\pi^*q)=\exists_\pi p\wedge q$
(for $\circ=\odot$ it is \L{}ukasiewicz equivariance, and for $\circ=\cdot$ it is
positive homogeneity $\varphi(q\mu)=q\varphi(\mu)$). We use
``Frobenius'' only for the $\wedge$ case and retain the label
$(\Frob_\circ)$ for continuity. The support-invariant column counterpart is
treated in Proposition~\ref{prop:support}.

\medskip\noindent\textbf{Notation.} We write $\MSet_n(\Omega)$ for the layer
of cardinality $n$, $\mathbf 0_n$ (or $\mathbf 0$) for the all-zero multiset
of cardinality $n$ (distinct from the empty multiset unless $n=0$),
$\delta_x$ for the one-element multiset at $x$, and
$\max\mu:=\max\supp(\mu)$ with $\max\supp(\varnothing)=0$. A displayed law
involving $\mu$ is in the multiset sense and one involving $T$ in the column
sense. A complete notation index is given in Appendix~\ref{sec:notation}.

\subsection{The logical reading of the axioms}\label{subsec:logical-reading}

Logically, $(\Mon)$ is the weakening rule ``adding a statement cannot decrease
the value'', while $(\Frob_\circ)$ is commutation with the truth-value
operation $\circ$ (capping at $q$ for $\wedge$, truncation shift for $\odot$).
In the support-invariant column reading, substitution-stability/naturality is
automatic (Proposition~\ref{prop:nat}) and $(\Mon)$ becomes
inclusion-monotonicity.

The classification theorems of \S\S\ref{sec:bool}--\ref{sec:luk} can therefore
be read as \emph{normal-form} theorems: each says that every quantifier
satisfying the two rules is represented by a normal form intrinsic to the
truth-value algebra (a variable threshold, a nested threshold family, or a
truncation-open up-set), and conversely that every such normal form satisfies
the rules. In \S\ref{sec:logic} we record the induced frame representation and
its inverse formulas. The MV-algebraic analogue is developed in \S\ref{sec:mv}.

\section{The multiset framework}\label{sec:multiset}

The multiset reading retains multiplicities and therefore expresses cardinality
thresholds such as ``at least $k$'' that are invisible after passing to
supports. We record here the elementary relation between the two readings.

Let $X$ be a set, let $\Omega$ be the truth-value algebra, and let
$\Omega^X$ be the set of $\Omega$-valued predicates on $X$. A
\emph{column-based quantifier family} is a rule assigning to every finite
indexed family $S=(p_i)_{i\in I}$ of predicates on $X$ (with $I$ finite, and
with repetitions allowed) a predicate $Q_X(S)\in\Omega^X$, natural under
precomposition: for every $f:Y\to X$, writing
$f^*S=(p_i\circ f)_{i\in I}$ with the same index set $I$, one has
$Q_Y(f^*S)=f^*Q_X(S)$. It is \emph{multiset-based} if there is
$\varphi:\MSet(\Omega)\to\Omega$ with
\[
Q_X(S)(x)=\varphi(\{\![p_i(x):i\in I]\!\}),
\]
where $\{\![-]\!\}$ denotes the multiset of truth values attained at $x$,
counted with the multiplicities of the index set $I$. Thus repeated
predicates, or distinct predicates that take the same value at $x$, are
retained as multiplicities.

\begin{proposition}[Naturality is automatic]\label{prop:nat}
Every multiset-based quantifier family is natural under substitution.
\end{proposition}

\begin{proof}
Let $f:Y\to X$ and $y\in Y$. Since $f^*S=(p_i\circ f)_{i\in I}$ keeps the
same indexing, multiplicities are preserved, and
\[
Q_Y(f^*S)(y)=\varphi(\{\![p_i(f(y)):i\in I]\!\})
=Q_X(S)(f(y))=f^*(Q_X(S))(y).\qedhere
\]
\end{proof}

The indexed-family convention is essential here. If $S$ were treated as a
set and $f^*S$ as a set of functions, two distinct predicates could become
equal after precomposition with $f$, so their multiplicity at a point would
be lost on the left-hand side while still being counted on the right. This
would violate naturality for quantifiers that genuinely depend on
multiplicities—for instance, the cardinality thresholds of
Theorem~\ref{thm:bool}. Passing to the support-invariant quotient of
Proposition~\ref{prop:support} removes precisely this excess data and
restores a set-based column reading.

\begin{definition}\label{def:support-invariant}
A \emph{column quantifier} is a map $\bar\varphi:\PowFin(\Omega)\to\Omega$.
We say that a multiset quantifier $\varphi$ is \emph{support-invariant} if
$\mathrm{supp}(\mu)=\mathrm{supp}(\nu)$ implies $\varphi(\mu)=\varphi(\nu)$.
Such an object depends only on the set of truth values present, not on their
multiplicities.
\end{definition}

\begin{proposition}[The column theory as the support-invariant quotient]
\label{prop:support}
Let $\mathrm{supp}:\MSet(\Omega)\to\PowFin(\Omega)$ be the support
map. Then:
\begin{enumerate}
\item[(i)] Support-invariant multiset quantifiers are in bijection with column
quantifiers $\bar\varphi:\PowFin(\Omega)\to\Omega$, via
$\varphi(\mu)=\bar\varphi(\mathrm{supp}(\mu))$.
\item[(ii)] Under this bijection, $(\Mon)$ for the coefficientwise order
corresponds to inclusion-monotonicity of $\bar\varphi$, and $(\Frob_\circ)$ to
the column law $(\Frob_\circ)$.
\item[(iii)] Consequently the finite-column theory is the support-invariant
quotient of the multiset theory.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is immediate. For (ii), $\mathrm{supp}(\mu\circ q)=\mathrm{supp}(\mu)\circ q$
for each of the three pointwise laws, so $(\Frob_\circ)$ for $\varphi$ is
equivalent to $(\Frob_\circ)$ for $\bar\varphi$. If $\mu\le\nu$
coefficientwise, then $\mathrm{supp}(\mu)\subseteq\mathrm{supp}(\nu)$.
Conversely, for finite $T\subseteq T'$, take
$\mu=\sum_{x\in T}\delta_x$ and $\nu=\sum_{x\in T'}\delta_x$. Part (iii)
combines (i) and (ii).
\end{proof}

Thus the multiset reading is a genuine refinement: the support-invariant
quotient forgets the cardinality data needed for thresholds and order
statistics.

\section{The \texorpdfstring{$\Bool$}{Bool} case: variable thresholds}
\label{sec:bool}

\begin{theorem}[Variable-threshold classification over $\Bool$]
\label{thm:bool}
A multiset-based quantifier
$\varphi:\MSet(\Bool)\to\Bool$ satisfies
$(\Frob_\wedge)$ and $(\Mon)$ if and only if it has the form
\[
\varphi(m_0,m_1)=\bigl[\,m_1\ge k(m_0)\,\bigr],
\]
where a multiset over $\Bool$ is identified with its pair of multiplicities
$(m_0,m_1)\in\mathbb{N}^2$, and
$k:\mathbb{N}\to\mathbb{N}_{\ge1}\cup\{\infty\}$ is non-increasing. In the
fibrewise multiset reading, i.e.\ applied to a finite indexed family
$S=(p_i)_{i\in I}$ of predicates on $X$ at a point $x$, this is
$Q_X(S)(x)=[\,m_1(x)\ge k(m_0(x))\,]$ with
$m_1(x)=|\{i\in I:p_i(x)=1\}|$ and $m_0(x)=|\{i\in I:p_i(x)=0\}|$.
\end{theorem}

\begin{proof}
Identify a multiset over $\Bool$ with its pair of multiplicities
$(m_0,m_1)\in\mathbb{N}^2$, so that $\varphi$ is a function
$\mathbb{N}^2\to\Bool$.

$(\Leftarrow)$ Frobenius at $q=1$ is the identity
$\varphi(m_0,m_1)=\varphi(m_0,m_1)$. At $q=0$ every entry is sent to $0$, so
the pair $(m_0,m_1)$ becomes the pair $(m_0+m_1,0)$. Then
$\varphi(m_0+m_1,0)=[0\ge k(m_0+m_1)]=0$ because $k\ge1$, as required by
Frobenius. For $(\Mon)$: increasing $m_1$ can only make the inequality
$m_1\ge k(m_0)$ go from false to true, so the value does not decrease, and
increasing $m_0$ replaces $k(m_0)$ by the smaller $k(m_0+1)$ while leaving
$m_1$ unchanged, so again the value does not decrease.

$(\Rightarrow)$ For fixed $m_0$ define
$k(m_0):=\min\{m_1:\varphi(m_0,m_1)=1\}$, with value $\infty$ if the set is
empty. This set is upward closed in $m_1$ by $(\Mon)$, whence
$\varphi(m_0,m_1)=[m_1\ge k(m_0)]$. By $(\Mon)$ in the first variable,
$m_0'\ge m_0\Rightarrow\varphi(m_0,m_1)\le\varphi(m_0',m_1)$, so for every
$m_1$ one has $m_1\ge k(m_0)\Rightarrow m_1\ge k(m_0')$, i.e.\
$k(m_0')\le k(m_0)$. Thus
$k$ is non-increasing. Finally $(\Frob_\wedge)$ at $q=0$ gives
$\varphi(m_0,0)=0$ for every $m_0$, so $k(m_0)\ge1$.
\end{proof}

\begin{corollary}\label{cor:bool}
The quantifiers of Theorem~\ref{thm:bool} whose threshold is constant,
$k\equiv c$ (with $c=\infty$ giving the bottom quantifier), are exactly the
cardinality thresholds $|\{p:p(x)=1\}|\ge c$. These are all
$(\Frob_\wedge)+(\Mon)$. The class with variable $k$
is strictly larger: for every finite $c>1$ (equivalently, every
$c\in\mathbb N_{\ge2}$), the threshold $k(m_0)=\max(1,c-m_0)$
depends genuinely on $m_0$ (it weakens the requirement $m_1\ge c$ when
false predicates are added). For $c=\infty$ the threshold is constant
and gives the bottom quantifier. \emph{Majority}, corresponding to
$k(m_0)=m_0+1$, is not non-increasing and therefore fails $(\Mon)$ for the
inclusion order. On a fixed arity it is, of course, monotone in the usual
coordinatewise sense (Remark~\ref{rem:orders}). The
minimal admissible threshold $k\equiv1$ is the existential quantifier
$\exists$.
\end{corollary}

\begin{proof}
A constant $k\equiv c$ plainly yields the cardinality threshold, which is
$(\Mon)$. Conversely, if the threshold function is independent of $m_0$, its
values are all equal to a single $c$, so it is constant. For majority, $k(m_0)=m_0+1$ is strictly increasing,
so it is not non-increasing, and indeed adding a predicate with value $0$ can
turn a strict majority into a non-majority, violating $(\Mon)$: with
$m_1=1,m_0=0$ one has $m_1\ge m_0+1$ (majority among the single predicate),
whereas with $m_1=1,m_0=1$ one has $m_1<m_0+1$ (no majority among two).
Finally $k\equiv1$ gives $[m_1\ge1]$, which holds
exactly when some predicate takes value $1$, i.e.\ $\exists$.
\end{proof}

Read through \S\ref{subsec:logical-reading}, Theorem~\ref{thm:bool} is the
Boolean normal-form theorem: the variable-threshold form represents exactly
the two rules. Its support-invariant quotient (Proposition~\ref{prop:support})
is the column-based theory. A $(\Frob_\wedge)$-satisfying column quantifier
must vanish on $\varnothing$ and on $\{0\}$, so under $(\Frob_\wedge)$ alone
there are four such quantifiers on $\Bool$ (three of them also satisfy
$(\Mon)$). Call one \emph{singleton-normalized} if it has value $0$ on
$\{0\}$ and $1$ on $\{1\}$. The two singleton-normalized ones are $\exists$
and $\forall'$, and the latter still fails $(\Mon)$.

\subsection{The dominance order}\label{subsec:dominance}

The results above are stated for multiset inclusion. On a \emph{fixed}
cardinality $n$, the dominance (weakening) order of Remark~\ref{rem:orders} is
the coordinatewise order $m_1\le m_1'$, and a quantifier is a function
$\varphi:\{0,\dots,n\}\to\Bool$ of $m_1$ (since $m_0=n-m_1$). Condition
$(\Frob_\wedge)$ at $q=0$ forces $\varphi(0)=0$, while at $q=1$ it is
automatic. Monotonicity for the dominance order says that $\varphi$ is
non-decreasing, so
\[
\varphi(m_1)=[\,m_1\ge k\,]
\]
for a unique $k\in\{1,\dots,n\}\cup\{\infty\}$. Thus, on a fixed cardinality,
the dominance-order $(\Frob_\wedge)+(\Mon)$ quantifiers are exactly the
cardinality thresholds. The inclusion-order class of
Theorem~\ref{thm:bool} is strictly larger, because it lets the threshold depend
on the number $m_0$ of false predicates. This is the precise sense in which the
inclusion order is the one appropriate to cardinality-sensitive quantifiers: it
records the size of the whole family, not only the number of true statements.
Under the dominance order, majority is monotone (it corresponds to
$k=\lfloor n/2\rfloor+1$ on cardinality $n$), in accordance with
Remark~\ref{rem:orders}.

\section{The chain case}\label{sec:chain}

Throughout this section $C=\{0,\tfrac1n,\dots,1\}$ ($n\ge1$) is a finite
\L{}ukasiewicz chain, and $\circ=\wedge$. For a multiset $\mu$ on $C$ and $a\in C$ we write
$\mu(\ge a)=\sum_{x\ge a}\mu(x)$ and $\mu|_{[0,a)}$ for the restriction.

\begin{definition}\label{def:threshold}
A threshold $k_a:\MSet([0,a))\to\mathbb{N}_{\ge1}\cup\{\infty\}$ is
\emph{non-increasing} if
$\nu\le\nu'$ implies $k_a(\nu')\le k_a(\nu)$, both orders being the order
relevant to $(\Mon)$. Thresholds are compared in $\mathbb{N}\cup\{\infty\}$
with $\infty$ as top, so that a \emph{larger} threshold is a
\emph{stronger} requirement (it demands more favourable truth values).
\end{definition}

The law $(\Frob_\wedge)$ is the single identity
$\varphi(\mu\wedge q)=\varphi(\mu)\wedge q$, tested for all $\mu$ and all
$q\in C$. The proof below uses only instances of this identity, applied either
with $\mu\wedge q=\mu$ (when $\mu$ is supported below $q$) or in general. We
work in the multiset reading. Column quantifiers are recovered by restricting
to multiplicities $0$ and $1$, as in Proposition~\ref{prop:support}.

\begin{theorem}[Chain classification]\label{thm:chain}
There is a bijection between quantifiers $\varphi:\MSet(C)\to C$ satisfying
$(\Frob_\wedge)$ and $(\Mon)$, and families $(k_a)_{a\in C}$ such that:
\begin{enumerate}
\item $k_0\equiv0$ on $\MSet([0,0))$ (the singleton consisting of the empty
multiset), and for $a>0$,
$k_a:\MSet([0,a))\to\mathbb{N}_{\ge1}\cup\{\infty\}$ is non-increasing.
\item The \emph{nesting condition} holds: for all $a\le b$ and all $\mu$,
\[
\mu(\ge b)\ge k_b(\mu|_{[0,b)})\ \Longrightarrow\
\mu(\ge a)\ge k_a(\mu|_{[0,a)}).
\]
\end{enumerate}
The bijection is
\[
\varphi(\mu)=\max\{a\in C:\mu(\ge a)\ge k_a(\mu|_{[0,a)})\},
\qquad
k_a(\nu)=\min\{m\in\mathbb{N}:\varphi(\nu+m\delta_a)\ge a\},
\]
where $\delta_a$ is the one-element multiset at $a$,
$\max\varnothing=0$, and $\min\varnothing=\infty$ in the extraction formula.
\end{theorem}

\begin{proof}
\emph{Extraction.} Given $\varphi$, define $k_a$ by the displayed formula. The
set $\{m:\varphi(\nu+m\delta_a)\ge a\}$ is upward closed in $m$ by $(\Mon)$,
so its minimum exists in $\mathbb{N}\cup\{\infty\}$.

\emph{$(\Mon)$ of $k_a$ in $\nu$.} If $\nu\le\nu'$, then
$\nu+m\delta_a\le\nu'+m\delta_a$, so $(\Mon)$ gives
$\varphi(\nu+m\delta_a)\le\varphi(\nu'+m\delta_a)$. Hence each admissible $m$
for $\nu$ is admissible for $\nu'$, and $k_a(\nu')\le k_a(\nu)$.

\emph{$k_a\ge1$ for $a>0$.} Let $\nu\in\MSet([0,a))$ and $s=\max\supp(\nu)<a$.
Since $\nu\wedge s=\nu$, $(\Frob_\wedge)$ at $q=s$ gives
$\varphi(\nu)=\varphi(\nu\wedge s)=\varphi(\nu)\wedge s\le s<a$. Thus $m=0$
is not admissible and $k_a(\nu)\ge1$. (If $\nu$ is an all-zero multiset choose
$s=0$, and the conclusion $\varphi(\nu)=0$ is then $(\Frob_\wedge)$ at $q=0$.) For $a=0$ the
condition $\varphi(\nu)\ge0$ always holds, so $k_0\equiv0$.

\emph{Level-set lemma.} For any $\varphi$ satisfying $(\Frob_\wedge)$ and
$(\Mon)$, and any $\mu,a$,
\[
\varphi(\mu)\ge a\iff\mu(\ge a)\ge k_a(\mu|_{[0,a)}).
\]
Put $m=\mu(\ge a)$ and $\nu=\mu|_{[0,a)}$. By $(\Frob_\wedge)$ at $q=a$,
$\varphi(\mu)\wedge a=\varphi(\mu\wedge a)=\varphi(\nu+m\delta_a)$. If
$k_a(\nu)=\infty$ both sides are false. If $k_a(\nu)=c$, then by $(\Mon)$
$\varphi(\nu+m\delta_a)\ge a\iff m\ge c$, while $\varphi(\mu)\wedge a=a\iff
\varphi(\mu)\ge a$.

\emph{Reconstruction.} For the family extracted from $\varphi$, the level-set
lemma shows $\{a:\mu(\ge a)\ge k_a(\mu|_{[0,a)})\}=\{a\le\varphi(\mu)\}$,
whose maximum is $\varphi(\mu)$ because $\varphi(\mu)\in C$ is attained.
Hence the two displayed maps are mutually inverse, thresholds being compared
pointwise in the order fixed above: applying extraction to $\varphi$ and then
reconstruction returns $\varphi$. Applying reconstruction and then extraction
returns $(k_a)$, since for the reconstructed $\varphi$ the equivalence
$\varphi(\nu+m\delta_a)\ge a\iff m\ge k_a(\nu)$ is immediate from the definition
of the admissible set and the nesting condition, so
$k'_a(\nu)=\min\{m:m\ge k_a(\nu)\}=k_a(\nu)$ for every
$\nu\in\MSet([0,a))$.

\emph{Frobenius and monotonicity from nesting.} Suppose $\varphi$ is
reconstructed from a nested family $(k_a)$. For $(\Frob_\wedge)$: capping at
$q$ preserves upper tails below $q$, so for $b\le q$ the condition at $b$
agrees between $\mu\wedge q$ and $\mu$, while for $b>q$ it fails
($(\mu\wedge q)(\ge b)=0<k_b$ and $k_b\ge 1$). Hence
$\varphi(\mu\wedge q)=\max([0,q]\cap\{b:\text{condition}(\mu,b)\})=q\wedge
\varphi(\mu)$, the last equality by nesting: the admissible set is a down-set
in $C$. That is, $\varphi(\mu\wedge q)=q\wedge\varphi(\mu)$ for all
$\mu,q$, which is precisely $(\Frob_\wedge)$ as stated in
Definition~\ref{def:frob}. For $(\Mon)$: let $\mu\le\mu'$ and
$a=\varphi(\mu)$. Then $\mu(\ge a)\ge k_a(\mu|_{[0,a)})$. Since
$\mu'(\ge a)\ge\mu(\ge a)$ and, by order-reversing of $k_a$ in $\nu$,
$k_a(\mu'|_{[0,a)})\le k_a(\mu|_{[0,a)})$, we get
$\mu'(\ge a)\ge k_a(\mu'|_{[0,a)})$, i.e.\ $\varphi(\mu')\ge a$.
\end{proof}

\section{Extraction and reconstruction on the unit interval}\label{sec:interval}

Let $C=[0,1]$ with $\wedge=\min$ and $\vee=\max$. For a multiset $\mu$ on
$[0,1]$ put $\mu([a,1])=\sum_{x\ge a}\mu(x)$ and let $\mu|_{[0,a)}$ be the
restriction. Replacing $\max$ by $\sup$ in Theorem~\ref{thm:chain} does not
give a classification by conditions on the thresholds alone, because the
admissible set of a putative family need not be closed. We therefore record
the resulting extraction-reconstruction parametrization.

\begin{definition}\label{def:cont}
Let $(k_a)_{a\in[0,1]}$ have $k_0\equiv0$ on
$\MSet([0,0))$ (the singleton consisting of the empty multiset) and
$k_a:\MSet([0,a))\to
\mathbb{N}_{\ge1}\cup\{\infty\}$ for $a>0$. The \emph{admissible set} of a
multiset $\mu$ is
\[
S(\mu):=\bigl\{a\in[0,1]:\mu([a,1])\ge k_a(\mu|_{[0,a)})\bigr\}.
\]
We say $(k_a)$ is an \emph{extracted family} if (i) each $k_a$ is
non-increasing in $\nu$ on $\MSet([0,a))$ (the order-reversing part of the
nesting condition of Theorem~\ref{thm:chain}), and (ii) $S(\mu)$ is a closed
interval of the form $[0,c]$ with $c\in[0,1]$ for every $\mu$. Condition (ii)
forces the admissible sets to be down-sets in $a$, hence forces the nesting
condition of Theorem~\ref{thm:chain}. Conversely,
Proposition~\ref{prop:interval} shows that (i)--(ii) characterize the image of
the extraction map. Since (ii) refers to $S(\mu)$, this is an image
parametrization rather than a classification by conditions on the $k_a$ alone.
Extracted families are ordered pointwise: $(k_a)\preceq(\ell_a)$ if
$k_a(\nu)\le\ell_a(\nu)$ for all $a$ and all $\nu$ in the appropriate
domain.
\end{definition}

\begin{proposition}[Extraction--reconstruction (image parametrization) on the unit interval]\label{prop:interval}
Extraction from a quantifier $\varphi:\MSet([0,1])\to[0,1]$ satisfying
$(\Frob_\wedge)$ and $(\Mon)$ produces a family $(k_a)_{a\in[0,1]}$ in the
class of Definition~\ref{def:cont}, and conversely every such family
reconstructs an admissible quantifier. Explicitly, the maps
\[
\varphi\longmapsto k_a(\nu):=\min\{m\in\mathbb{N}:
\varphi(\nu+m\delta_a)\ge a\},\qquad
(k_a)\longmapsto\varphi(\mu):=\max S(\mu),
\]
are mutually inverse, where $\delta_a$ is the one-element multiset at $a$,
the value $\infty$ is taken when the set defining $k_a(\nu)$ is empty, and
the maximum in $S(\mu)$ exists because $S(\mu)$ is a closed interval
containing $0$ (so in particular is nonempty).
Thus extraction is a bijection onto the class of Definition~\ref{def:cont}.
In particular, for every admissible $\varphi$ the admissible sets $S(\mu)$ of
its extracted family are the closed intervals $[0,\varphi(\mu)]$.
\end{proposition}

\begin{proof}
We first record the level-set lemma, which holds for \emph{every} admissible
$\varphi$ and its extracted family, independently of any closedness
hypothesis. For all $\mu,a$, using $(\Frob_\wedge)$ at $q=a$,
\[
\varphi(\mu)\wedge a=\varphi(\mu\wedge a)=\varphi(\nu+m\delta_a),
\qquad\nu=\mu|_{[0,a)},\ m=\mu([a,1]).
\]
Since $k_a(\nu)=\min\{m':\varphi(\nu+m'\delta_a)\ge a\}$ and
$\varphi(\nu+m'\delta_a)$ is nondecreasing in $m'$ by $(\Mon)$, we get
\[
\varphi(\mu)\ge a\iff\varphi(\mu)\wedge a=a\iff m\ge k_a(\nu),
\]
with the convention $m\ge\infty$ false. Hence
$S(\mu)=\{a:\varphi(\mu)\ge a\}=[0,\varphi(\mu)]$, which is a closed interval
of the form $[0,c]$. Hence condition (ii) of Definition~\ref{def:cont} holds
and $\max S(\mu)=\varphi(\mu)$, so extraction followed by reconstruction is the
identity. It remains to check the threshold conditions in
Definition~\ref{def:cont}. For $a>0$ and
$\nu\in\MSet([0,a))$, put $s=\max\supp(\nu)<a$ (with $s=0$ if $\nu$ is
all-zero). Since $\nu\wedge s=\nu$, $(\Frob_\wedge)$ at $q=s$ gives
$\varphi(\nu)=\varphi(\nu\wedge s)=\varphi(\nu)\wedge s\le s<a$, so $m=0$ is
not admissible and $k_a(\nu)\ge1$. If $\nu\le\nu'$, then
$\nu+m\delta_a\le\nu'+m\delta_a$ for every $m$, and $(\Mon)$ shows that every
admissible $m$ for $\nu$ is admissible for $\nu'$. Hence
$k_a(\nu')\le k_a(\nu)$, i.e.\ $k_a$ is non-increasing in $\nu$. Thus the
extracted family is an extracted family in the sense of
Definition~\ref{def:cont}.

For the other direction, extraction of the reconstructed $\varphi=\max S$:
the defining formula for $S$ in a \emph{given} extracted family gives
$S(\mu)=\{a:\mu([a,1])\ge k_a(\mu|_{[0,a)})\}$, and by definition it is closed,
so $\max S$ is attained. Then $k'_a(\nu)=\min\{m:\max S(\nu+m\delta_a)\ge a\}
=\min\{m:m\ge k_a(\nu)\}=k_a(\nu)$, because $m\ge k_a(\nu)$ is equivalent to
$a\in S(\nu+m\delta_a)$, and this is equivalent to $\max S(\nu+m\delta_a)\ge
a$.

\emph{Reconstruction is admissible.} Let $\varphi=\max S$ for an extracted
family. Condition (ii) says that each $S(\mu)$ is an interval containing $0$.
Hence each $S(\mu)$ is a down-set. This gives the nesting condition, while the
non-increasingness of the $k_a$ is the remaining part of condition (i). For $(\Frob_\wedge)$,
$(\mu\wedge q)([a,1])=0$ for $a>q$ while
$k_a\ge1$, and for $a\le q$ the count agrees with that for $\mu$,
$(\mu\wedge q)([a,1])=\mu([a,1])$. Hence
$S(\mu\wedge q)=[0,q]\cap S(\mu)$, which is a closed interval containing $0$,
so $S(\mu\wedge q)$ is admissible and
\[
\varphi(\mu\wedge q)=\max(S(\mu\wedge q))
=\max([0,q]\cap S(\mu))=q\wedge\max S(\mu)=\varphi(\mu)\wedge q.
\]
For $(\Mon)$, the argument of Theorem~\ref{thm:chain} applies verbatim.
\end{proof}

\begin{remark}[Sharpness of the closedness]\label{rem:sharp}
Without the closedness requirement on $S(\mu)$, the reconstruction
$\varphi=\sup S$ is still admissible: nesting alone makes each $S(\mu)$ a
down-set, which suffices for $(\Frob_\wedge)$ and $(\Mon)$. But the maximum
need not be attained, and the extraction-reconstruction pair is not injective
on families. Let $(k_a)$ be
the family with $k_0\equiv0$, $k_a\equiv1$ for $0<a<1$, and
$k_1\equiv\infty$, and let $(k'_a)$ be the family with $k'_0\equiv0$ and
$k'_a\equiv1$ for $0<a\le1$. The nesting condition holds for
both. For the first family the case $b=1$ is vacuous because $k_1=\infty$, while
for the second family $k'_1=1$, and the case $b=1$ reads
$\mu([1,1])\ge1\Rightarrow\mu([a,1])\ge1$ for $a\le1$, which is clear. For
$b<1$ the implication
$\mu([b,1])\ge1\Rightarrow\mu([a,1])\ge1$ for $a\le b$ is clear for both.
The admissible sets of the two families agree except at $a=1$, where they
differ for every multiset containing a $1$. For the multiset $\mu=\{1\}$ one
has $S(\mu)=[0,1)$ for the first family and $S(\mu)=[0,1]$ for the second. The suprema are equal, so
$\sup S$ does not separate the two families and the reconstruction is not
injective. Moreover, the extracted family of $\sup S$ returns the finite
threshold $1$ at $a=1$ in this example, not the phantom value $\infty$.
Closedness rules out exactly this
``phantom threshold'' $k_1=\infty$ at a point attained only in the limit
$a\to1^-$, and it is a \emph{proved} property of extraction (level-set lemma),
not an extra hypothesis.
\end{remark}

\begin{theorem}[Structure]\label{thm:struct}
The set $\mathcal{L}$ of quantifiers on $[0,1]$ satisfying
$(\Frob_\wedge)$ and $(\Mon)$ is a complete lattice under pointwise meet and
join, with top $\varphi^{\vee}(\mu)=\max\supp(\mu)$ (the existential
quantifier, with the convention $\max\varnothing=0$) and bottom
$\varphi^{\bot}\equiv0$. The poset of extracted threshold families of
Definition~\ref{def:cont}, ordered pointwise, is a complete lattice, and the
extraction map $\varphi\mapsto(k_a^\varphi)$ is an order-reversing bijection
from $\mathcal{L}$ onto it, hence an order isomorphism from
$\mathcal{L}^{\mathrm{op}}$ onto this poset. In the extracted-family lattice,
infinite infima need not be computed pointwise, while infinite suprema are
pointwise (Remark~\ref{rem:pointwise-extracted}).
\end{theorem}

\begin{proof}
Closure under pointwise meets: if $\varphi,\psi$ satisfy $(\Frob_\wedge)$,
then
\[
(\varphi\wedge\psi)(\mu\wedge q)
=\min(\varphi(\mu\wedge q),\psi(\mu\wedge q))
=\min(\varphi(\mu)\wedge q,\psi(\mu)\wedge q)
=(\varphi\wedge\psi)(\mu)\wedge q,
\]
and similarly for joins and arbitrary infima and suprema, because in the
complete chain $[0,1]$ the operations $\min$ and $\max$ distribute over
arbitrary nonempty suprema and infima as well as over binary meets and joins.
Hence $\mathcal{L}$ is a complete sublattice of the pointwise-ordered function
lattice and is bounded. The top is $\varphi^{\vee}(\mu)=\max\supp(\mu)$ (with
$\max\varnothing=0$): for an all-zero multiset $\mu=\mathbf 0_n$ both sides
are $0$, while for any non-all-zero $\mu$, $(\Frob_\wedge)$
holds since $\max\supp(\mu\wedge q)=\min(\max\supp\mu,q)$, and if
$\varphi(\mu)>\max\supp(\mu)$ with $q=\max\supp(\mu)$, then $\mu\wedge q=\mu$
and $(\Frob_\wedge)$ gives $\varphi(\mu)=\varphi(\mu\wedge q)=\varphi(\mu)\wedge q$,
whence $\varphi(\mu)\le q$, a contradiction. The order-isomorphism to the opposite
of the extracted-family poset follows because $\varphi\le\varphi'$ iff, for all
$\nu,a$, $\{m:\varphi(\nu+m\delta_a)\ge a\}\subseteq
\{m:\varphi'(\nu+m\delta_a)\ge a\}$, i.e.\
$k_a^{\varphi}\ge k_a^{\varphi'}$. The order-reversing bijection transports
the complete-lattice structure to the extracted-family poset.
\end{proof}

\begin{remark}[Pointwise operations on extracted families]\label{rem:pointwise-extracted}
For nonempty finite families (and in particular for binary meets and joins)
the pointwise operations on extracted families correspond to meets and joins
of quantifiers. For arbitrary infinite families on $[0,1]$, pointwise infima
of extracted families need not be extracted. Indeed, let
\[
\varphi_n(\mu)=\min\bigl(\max\supp\mu,\,1-\tfrac1n\bigr)\qquad(n\ge2).
\]
Each $\varphi_n$ satisfies $(\Frob_\wedge)$ and $(\Mon)$, and its extracted
family is $k_0^{(n)}\equiv0$, $k_a^{(n)}(\nu)=1$ for $0<a\le1-\tfrac1n$, and
$k_a^{(n)}(\nu)=\infty$ for $a>1-\tfrac1n$. The pointwise infimum over $n$ is
$k_0\equiv0$, $k_a\equiv1$ for $0<a<1$, and $k_1\equiv\infty$, which is not
extracted: for $\mu=\{1\}$ one has $S(\mu)=[0,1)$, not a closed interval. The
extracted family of $\sup_n\varphi_n(\mu)=\max\supp\mu$ instead has
$k_a\equiv1$ for $0<a\le1$ with $k_0\equiv0$. In contrast, the pointwise
supremum of any nonempty family $(k^{(i)})$ of extracted families is again
extracted: if $K_a(\nu)=\sup_i k_a^{(i)}(\nu)$, then
\[
S_K(\mu)=\bigcap_i S_{k^{(i)}}(\mu),
\]
which is an intersection of closed intervals containing $0$, hence a closed
interval containing $0$. Thus $K$ is extracted and is the pointwise supremum in
the extracted-family poset. Therefore the complete-lattice operations on
extracted families are not pointwise for infinite infima, whereas infinite
suprema are pointwise.
\end{remark}

\section{The \texorpdfstring{\L{}ukasiewicz}{Lukasiewicz} case}\label{sec:luk}

Let $C=[0,1]$ with the \L{}ukasiewicz product
$x\odot q=\max(0,x+q-1)$. This is the standard MV-algebra of \L{}ukasiewicz
logic \cite{Chang,CDM,Mundici}. Multisets in $\MSet([0,1])$ represent finite
families of truth values. For $a\in[0,1]$ put
$T_a\mu=\mu\odot(1-a)$. Thus $T_a$ replaces every entry $x$ of $\mu$ by
$\max(0,x-a)$, i.e.\ shifts every value down by $a$.

\begin{definition}\label{def:truncation-open}
A subset $E\subseteq\MSet([0,1])$ is an
\emph{up-set} if $\mu\in E$ and $\mu\le\nu$ imply $\nu\in E$. It is
\emph{truncation-open} if
$E=\{\mu:\exists a\in(0,1],\ T_a\mu\in E\}$. Throughout, an \emph{all-zero multiset}
is a multiset all of whose entries are $0$, of any finite cardinality. The empty
multiset is the all-zero multiset of cardinality $0$.
\end{definition}

\begin{theorem}[\L{}ukasiewicz classification]\label{thm:luk}
There is a bijection between quantifiers
$\varphi$ from $\MSet([0,1])$ to $[0,1]$
satisfying $(\Frob_\odot)$ and $(\Mon)$ and
truncation-open up-sets $E\subseteq\MSet([0,1])$ containing no all-zero
multiset (in particular the empty multiset is not in $E$). It is given by
\[
\varphi_E(\mu)=\sup\{a\in[0,1]:T_a\mu\in E\},
\qquad
E(\varphi)=\varphi^{-1}\bigl((0,1]\bigr),
\]
with the convention $\sup\varnothing=0$.
\end{theorem}

\begin{proof}
\emph{Well-definedness.} $\varphi_E(\mathbf 0)=0$ because
$T_a\mathbf 0=\mathbf 0\notin E$ for all $a$, and $\varphi_E(\mu)\in[0,1]$.

\emph{$(\Mon)$.} If $\mu\le\nu$ then $T_a\mu\le T_a\nu$. Since $E$ is an
up-set, $T_a\mu\in E\Rightarrow T_a\nu\in E$, so the admissible set of $\mu$
is contained in that of $\nu$ and $\varphi_E(\mu)\le\varphi_E(\nu)$.

\emph{$(\Frob_\odot)$.} By associativity and
$x\odot y=\max(0,x+y-1)$,
\[
T_a(\mu\odot q)=(\mu\odot q)\odot(1-a)=\mu\odot(q\odot(1-a))
=T_{1-q+a}\mu
\]
(the last equality with the convention $T_b\mu=\mathbf 0_{|\mu|}$ for $b\ge1$,
matching $\mu\odot0=\mathbf 0_{|\mu|}$). Hence
\[
\varphi_E(\mu\odot q)
=\sup\{a:T_{1-q+a}\mu\in E\}
=\sup\{b-(1-q):b\in[1-q,1],\ T_b\mu\in E\}.
\]
The set $\{b:T_b\mu\in E\}$ is downward closed in $[0,1]$: if $T_a\mu\in E$
and $b<a$, then $T_{a-b}(T_b\mu)=T_a\mu\in E$, so $T_b\mu\in E$ by the reverse
direction of truncation-openness. Hence it is $[0,c)$ or $[0,c]$ with
$c=\varphi_E(\mu)$, including the empty case $c=0$. Intersecting with
$[1-q,1]$ and taking the supremum of $b-(1-q)$, with the convention
$\sup\varnothing=0$, gives
\[
\varphi_E(\mu\odot q)=\max\bigl(0,\varphi_E(\mu)-(1-q)\bigr)
=\max\bigl(0,\varphi_E(\mu)+q-1\bigr)=\varphi_E(\mu)\odot q.
\]

\emph{Injectivity.} For a truncation-open up-set $E$,
\[
E(\varphi_E)=\{\mu:\varphi_E(\mu)>0\}
=\{\mu:\exists a>0,\ T_a\mu\in E\}=E.
\]

\emph{Surjectivity.} Given $\varphi$ satisfying $(\Frob_\odot)$ and $(\Mon)$,
put $E=\varphi^{-1}((0,1])$. For every all-zero multiset $\mu$ one has
$\mu\odot0=\mu$, so $(\Frob_\odot)$ at $q=0$ gives
$\varphi(\mu)=\varphi(\mu)\odot0=0$. Hence $E$ contains no all-zero multiset.
Moreover,
\[
\varphi_E(\mu)=\sup\{a:\varphi(T_a\mu)>0\}
=\sup\{a:\varphi(\mu)\odot(1-a)>0\}
=\sup\{a:\varphi(\mu)>a\}=\varphi(\mu),
\]
using $(\Frob_\odot)$ and $\varphi(\mu)\odot(1-a)=\max(0,\varphi(\mu)-a)>0
\iff a<\varphi(\mu)$. Finally $E$ is a truncation-open up-set: it is an
up-set by $(\Mon)$. If $\mu\in E$, then
$\varphi(T_a\mu)=\varphi(\mu)\odot(1-a)>0$ for $0<a<\varphi(\mu)$, so
$T_a\mu\in E$ for some small $a>0$. Conversely, if $T_a\mu\in E$ for some
$a>0$, then
\[
0<\varphi(T_a\mu)=\varphi(\mu)\odot(1-a)\le\varphi(\mu),
\]
so $\mu\in E$. Thus $E=\{\mu:\exists a>0,\ T_a\mu\in E\}$.
\end{proof}

\begin{corollary}\label{cor:luk-ex}
Concrete elements of the class of Theorem~\ref{thm:luk} are:
\begin{itemize}
\item $\exists$: $E$ is the set of multisets with a positive entry,
$\varphi(\mu)=\max\supp(\mu)$.
\item For $k\ge1$, the $k$-th order statistic:
$E=\{\mu:\sum_{x>0}\mu(x)\ge k\}$ (the multisets with at least $k$ positive
entries, counted with multiplicity),
$\varphi(\mu)=x_{(k)}(\mu)$, where
$x_{(1)}\ge x_{(2)}\ge\cdots$ are the order statistics.
\item More generally, for the $k$-th order statistic the up-set $E$ can
be written as the union, over $a>0$, of the lattice level sets
$\{\mu:\mu([a,1])\ge k\}$. The individual level sets at $a>0$ are generally
not truncation-open and hence are not themselves elements of the
\L{}ukasiewicz class.
\end{itemize}
Here $x_{(k)}(\mu)=0$ when $|\mu|<k$, in accordance with the convention of
Appendix~\ref{sec:notation}. These are the step-weight order statistics. Their
non-degenerate subnormalized weighted averages are \emph{not} in the class. This is
Proposition~\ref{prop:nochoquet} below.
\end{corollary}

\begin{proof}
For the first, $T_a\mu$ has a positive entry if and only if
$\max\supp\mu>a$. For the second,
$T_a\mu$ has at least $k$ positive entries iff at least $k$ entries of $\mu$
exceed $a$ (shifting preserves cardinality), so
$E=\{\mu:\sum_{x>0}\mu(x)\ge k\}$ is a truncation-open up-set and
$\varphi_E(\mu)=\sup\{a:x_{(k)}(\mu)>a\}=x_{(k)}(\mu)$.
\end{proof}

\begin{example}[The class is larger than the order statistics and not
value-monotone]\label{ex:notvaluemonotone}
Let
\[
E_0=\bigl\{\mu\in\MSet([0,1]):\ \exists\,\gamma>0,\ \mu(\gamma)\ge2\bigr\}.
\]
Then $E_0$ is a truncation-open up-set containing no all-zero multiset:
if $\mu\in E_0$ and $0<a<\gamma$, then $T_a\mu\in E_0$, and conversely, if
$T_a\mu\in E_0$ for some $a>0$, then two entries of $\mu$ are equal to
$\gamma+a>0$, so $\mu\in E_0$. Hence, by Theorem~\ref{thm:luk},
\[
\varphi_{E_0}(\mu)=\max\{\gamma>0:\mu(\gamma)\ge2\},
\]
the largest value occurring at least twice (with $\max\varnothing=0$), is a
\L{}ukasiewicz quantifier. It is
symmetric and positively homogeneous for the ordinary product, meaning that
$\varphi(q\mu)=q\varphi(\mu)$ for every scalar $q\in[0,1]$, where $q\mu$ is
obtained by multiplying every entry of $\mu$ by $q$ (and $\varphi$ satisfies
$(\Frob_\odot)$ by Theorem~\ref{thm:luk}), but it is not a weighted sum of
order statistics: on the two-entry layer
$\varphi_{E_0}(\{1,1-\varepsilon\})=0$ for every $0<\varepsilon<1$, while
$\varphi_{E_0}(\{1,1\})=1$, so it is discontinuous at $\{1,1\}$ with respect
to the symmetric-product (quotient) topology on
$\MSet_2([0,1])\cong[0,1]^2/\mathfrak S_2$, whereas weighted sums of order
statistics are continuous there. It is not
value-monotone: with $\mu=\{\tfrac12,\tfrac12\}$ and $\nu=\{0.9,0.6\}$ one has
$\mu\le_{\mathrm{dom}}\nu$, while
\[
\varphi_{E_0}(\mu)=\tfrac12>0=\varphi_{E_0}(\nu).
\]
Thus $(\Frob_\odot)+(\Mon)$ does not imply value-monotonicity. Proposition~\ref{prop:nochoquet}
shows more strongly that, among subnormalized weighted ordered statistics
$C_w$ with nonnegative weights summing to at most $1$, the only restrictions
that agree with a global \L{}ukasiewicz quantifier on a fixed layer are the
order statistics. In particular, this holds among value-monotone symmetric
Choquet integrals (Corollary~\ref{cor:luk-ex} and
Proposition~\ref{prop:nochoquet}).
\end{example}

\begin{proposition}[Subnormalized symmetric Choquet integrals in the \L{}ukasiewicz class]\label{prop:nochoquet}
Let $n\ge1$, let $w=(w_1,\dots,w_n)$ with $w_i\ge0$ and
$\sum_i w_i\le1$, and let
\[
C_w(\mu)=\sum_{i=1}^n w_i\,x_{(i)}(\mu)
\]
be the associated weighted ordered statistic on $\MSet_n([0,1])$, with
$w\ne0$. When $\sum_iw_i=1$ this is the usual symmetric Choquet integral, and
allowing $\sum_iw_i\le1$ gives a subnormalized version. The condition
$\sum_iw_i\le1$ ensures that $C_w$ takes values in $[0,1]$. Call $C_w$ \emph{non-degenerate} if at least two of the weights
$w_i$ are positive. If $C_w$ agrees with a \L{}ukasiewicz quantifier
$\varphi_E$ on $\MSet_n([0,1])$, then $w=e_j$ for some $j$, where $e_j$ is the
$j$-th standard basis vector of $\mathbb R^n$, i.e.\ $C_w=x_{(j)}$ is an order
statistic. Thus every subnormalized weighted ordered statistic with
$w\ne e_j$ (degenerate or not) fails to extend to a global quantifier in the
class of Theorem~\ref{thm:luk}. In particular, this holds for every
non-degenerate subnormalized symmetric Choquet integral.
\end{proposition}

\begin{proof}
Assume $C_w=\varphi_E$. For $\mu$ and $a$, the decreasing rearrangement of
$T_a\mu$ is $(\max(0,x_{(i)}-a))_i$, so
\[
C_w(T_a\mu)=\sum_{i=1}^n w_i\,(x_{(i)}-a)^{+}.
\]
Since $w\ne0$, this is positive if and only if some $i$ with $w_i>0$ has
$x_{(i)}>a$, i.e.\ if and only if $a<x_{(j)}(\mu)$, where
$j=\min\{i:w_i>0\}$. Since
$E=\varphi_E^{-1}((0,1])$, we get
\[
\varphi_E(\mu)=\sup\{a:T_a\mu\in E\}
=\sup\{a:C_w(T_a\mu)>0\}=x_{(j)}(\mu).
\]
Thus $C_w=x_{(j)}$ on $\MSet_n([0,1])$. For $n\ge2$, on the nonempty open cone
\(1>x_1>\cdots>x_n>0\) the order statistics are the coordinate functions and
are linearly independent, so $w=e_j$. For $n=1$ the equality $C_w=x_{(1)}$
directly forces $w_1=1$. Hence any $w\ne e_j$ fails, including the degenerate
subnormalized weights $c\,e_j$ with $0<c<1$. A non-degenerate weighted average
has at least two positive weights and therefore fails as well.
\end{proof}

\begin{corollary}[Value-monotone \L{}ukasiewicz quantifiers]\label{cor:valuemon-luk}
Let $E\subseteq\MSet([0,1])$ be a truncation-open up-set containing no
all-zero multiset, and let $\varphi_E$ be the associated quantifier of
Theorem~\ref{thm:luk}. Then $\varphi_E$ is value-monotone if and only if $E$
is also an up-set for the dominance order on every fixed-cardinality layer
$\MSet_n([0,1])$.
\end{corollary}

\begin{proof}
Suppose first that $\varphi_E$ is value-monotone. If
$\mu,\nu\in\MSet_n([0,1])$ satisfy $\mu\le_{\mathrm{dom}}\nu$ and
$\mu\in E$, then $\varphi_E(\mu)>0$, so
\[
\varphi_E(\nu)\ge\varphi_E(\mu)>0,
\]
hence $\nu\in E$. Thus $E$ is a dominance up-set on every layer.

Conversely, assume that $E$ is a dominance up-set on every layer, and let
$\mu\le_{\mathrm{dom}}\nu$. If $\mu\notin E$, then
$\varphi_E(\mu)=0\le\varphi_E(\nu)$. If $\mu\in E$, then $\nu\in E$. For
every $a\in[0,1]$ with $T_a\mu\in E$, the map $x\mapsto\max(0,x-a)$ is
nondecreasing, so $T_a\mu\le_{\mathrm{dom}}T_a\nu$. Since $T_a\mu$ and
$T_a\nu$ have the same cardinality, the dominance up-set condition gives
$T_a\nu\in E$. Hence
\[
\{a:T_a\mu\in E\}\subseteq\{a:T_a\nu\in E\},
\]
and therefore $\varphi_E(\mu)\le\varphi_E(\nu)$. Thus $\varphi_E$ is
value-monotone.
\end{proof}

\section{Quantifiers on MV-algebras}\label{sec:mv}

The chain results of \S\S\ref{sec:bool}--\ref{sec:luk} are the one-dimensional
case of a theory that makes sense over any logical algebra carrying a monoidal
product. In this section we prove the MV-algebraic core: the classification on
complete no-jump and finite MV-chains, factorisation through every ideal, the
product decomposition, and the Boolean-algebra case. The level-set and
diagonal-spectrum formulations are recorded alongside these results. General
simple, perfect, and mixed MV-algebras are left as open problems.

\subsection{MV-algebras and quantifiers}\label{subsec:mvprelim}

\begin{definition}[MV-algebras]\label{def:mv-algebra}
An \emph{MV-algebra} is a structure $(A,\oplus,\neg,0)$ satisfying the
equations of \cite[Chapter 1]{CDM}. We use the standard derived operations
\[
x\odot y=\neg(\neg x\oplus\neg y),\qquad
1=\neg0,\qquad
x\le y\iff \neg x\oplus y=1,\qquad
x\ominus y=x\odot\neg y .
\]
Thus $(A,\le)$ is a bounded distributive lattice, $\odot$ is the \L{}ukasiewicz
product, and $A$ is an MV-chain exactly when it is a chain. A Boolean algebra
is the special case in which $x\oplus y=x\vee y$ and $x\odot y=x\wedge y$.
\end{definition}

Every MV-chain is of
the form \(\Gamma(G,u)\) for a linearly ordered abelian group \(G\) and a unit
\(u\) \cite{CDM,Mundici}. We use this representation in the proofs below.

\begin{definition}[Ideals and spectra]\label{def:ideals}
An \emph{ideal} $I\subseteq A$ is a nonempty down-set closed under $\oplus$.
Ideals are taken proper unless stated otherwise. An ideal is
\emph{prime} if $A/I$ is a chain, and \emph{maximal} if it is maximal proper.
We write $\mathrm{Spec}(A)$ for the set of prime ideals and $\mathrm{Max}(A)$
for the set of maximal ideals. An MV-algebra is
\emph{semisimple} if the intersection of its maximal ideals is $\{0\}$.
\end{definition}

The quotient $A/I$ is an
MV-algebra and $\pi_I:A\to A/I$ is a surjective homomorphism. By
Chang's completeness theorem the simple MV-algebras are exactly the
subalgebras of $[0,1]$ \cite{Chang,CDM}.

\begin{definition}[Quantifiers on MV-algebras]\label{def:mv-quantifier}
Let $\MSet(A)$ be the set of finitely supported multisets over $A$. For
$\mu\in\MSet(A)$ and $q\in A$ we write $\mu\odot q$ for the multiset
$(\mu\odot q)(s)=\sum_{x:\,x\odot q=s}\mu(x)$. A \emph{quantifier} is a map
$\varphi:\MSet(A)\to A$. It satisfies $(\Mon)$ if $\mu\le\nu$
coefficientwise implies $\varphi(\mu)\le\varphi(\nu)$, and $(\Frob_\odot)$ if
$\varphi(\mu\odot q)=\varphi(\mu)\odot q$ for all $\mu,q$. It is
\emph{value-monotone} if, on each fixed cardinality, $\mu\le_{\mathrm{dom}}\nu$
implies $\varphi(\mu)\le\varphi(\nu)$, where $\le_{\mathrm{dom}}$ is the
pairing order of Definition~\ref{def:valuemon}. For $a\in A$ put
\[
T_a\mu=\mu\odot\neg a .
\]
\end{definition}

On $[0,1]$ this is the shift $\mu\odot(1-a)$ of \S\ref{sec:luk}.

\begin{remark}\label{rem:mv-failure}
For a general MV-algebra the single-up-set formula of Theorem~\ref{thm:luk}
fails. The four-element algebra $\{0,1\}^2$ with coordinatewise operations and
the existential quantifier $\varphi(\mu)=\bigvee_{x\in\mu}x$ satisfy
$(\Frob_\odot)$ and $(\Mon)$, but the reconstruction
$\varphi_E(\mu)=\bigvee\{a:T_a\mu\in E(\varphi)\}$ returns a different value:
for $\mu=\{(1,0)\}$ it returns $(0,1)$, which is incomparable with
$\varphi(\mu)=(1,0)$. In $\{0,1\}^3$, the value may even strictly exceed
$\varphi(\mu)$: for $\mu=\{(1,1,0)\}$ the join of the admissible $a$ is
$(1,1,1)$. For every MV-algebra the correct general formulation is the
level-set decoding of Remark~\ref{rem:levelset-mv}. The failure is
chain-theoretic: on a chain the
set $\{a:T_a\mu\in E\}$ is a down-set whose supremum is the admissible value
(and it has a greatest element in the finite-chain setting), while on a
non-chain its join may be incomparable with, or strictly above,
$\varphi(\mu)$.
\end{remark}

\subsection{Finite MV-chains and a transfer to no-jump chains}\label{subsec:mvchain}

The classification of Theorem~\ref{thm:luk} admits an order-theoretic proof
transfer to every complete MV-chain without jumps from below, with the unit
interval as principal instance. The finite-chain normal form follows
separately in Theorem~\ref{thm:finite-mvchain}.

\begin{theorem}[Order-theoretic transfer to complete no-jump MV-chains]\label{thm:mvchain}
Let $C$ be a complete MV-chain such that
$\sup\{a\in C:a<x\}=x$ for every $x>0$ (``no jumps from below''). Every densely
ordered complete MV-chain, and $C=[0,1]$ in particular, satisfies this. Then
the bijection of Theorem~\ref{thm:luk} holds with $C$ in place of $[0,1]$:
quantifiers $\varphi:\MSet(C)\to C$ satisfying $(\Frob_\odot)$ and $(\Mon)$
correspond to truncation-open up-sets $E\subseteq\MSet(C)$ containing no
all-zero multiset, where truncation-openness now means
$E=\{\mu\in\MSet(C):\exists a\in C\setminus\{0\},\ T_a\mu\in E\}$, via
\[
\varphi_E(\mu)=\sup\{a\in C:T_a\mu\in E\},
\qquad
E(\varphi)=\varphi^{-1}\bigl(C\setminus\{0\}\bigr).
\]
\end{theorem}

\begin{proof}
We follow the proof of Theorem~\ref{thm:luk}, using only the completeness of
$C$, the residuation of $\odot$, and the hypothesis
$\sup\{a\in C:a<x\}=x$ for $x>0$.

\emph{Well-definedness and $(\Mon)$.} $\varphi_E(\mathbf 0)=0$ because
$T_a\mathbf 0=\mathbf 0\notin E$ for every $a$. If $\mu\le\nu$, then
$T_a\mu\le T_a\nu$. Since $E$ is an up-set, the admissible set of $\mu$ is
contained in that of $\nu$, whence $\varphi_E(\mu)\le\varphi_E(\nu)$.

\emph{$(\Frob_\odot)$.} Let $q\in C$ and put $b=\neg q\oplus a$. By
associativity of $\odot$,
\[
T_a(\mu\odot q)=(\mu\odot q)\odot\neg a
=\mu\odot(q\odot\neg a)
=T_b\mu ,
\]
because $q\odot\neg a=\neg(\neg q\oplus a)=1-b$. Hence
\[
\varphi_E(\mu\odot q)
=\sup\{a\in C:\neg q\oplus a\in D_\mu\},
\qquad
D_\mu=\{b\in C:T_b\mu\in E\}.
\]
The set $D_\mu$ is a down-set of the chain $C$: if $T_a\mu\in E$ and $b<a$,
then $T_{a-b}(T_b\mu)=T_a\mu\in E$, so $T_b\mu\in E$ by the reverse direction
of truncation-openness. Its supremum is $\varphi_E(\mu)$, and the top element
$1\notin D_\mu$ because $T_1\mu=\mathbf 0_{|\mu|}\notin E$. Write $C=\Gamma(G,u)$ for a linearly ordered
abelian group $G$ with strong unit $u$, and use additive notation in \(G\). Then
\[
\neg q\oplus a=\min(u,u-q+a),
\]
which equals \(u-q+a\) for \(a\le q\), while for \(a>q\) it equals \(u\notin
D_\mu\). Hence the admissible \(a\)'s are precisely those in \([0,q]\) for which
\(u-q+a\in D_\mu\). Put \(c=\varphi_E(\mu)=\sup D_\mu\), with the convention
\(\sup\varnothing=0\). If \(c<u-q\), or if \(c=u-q\) and \(u-q\notin D_\mu\),
then every element of \(D_\mu\) lies strictly below \(u-q\), so no admissible
\(a\in[0,q]\) exists and the admissible set is empty. The remaining case
\(c=u-q\) with \(u-q\in D_\mu\) cannot occur: it would give
\[
T_{u-q}\mu=\mu\odot q\in E,
\]
so truncation-openness would supply \(r>0\) with \(T_r(\mu\odot q)\in E\).
Since \(T_r(T_{u-q}\mu)\) is not all-zero, this composition equals
\(T_{u-q+r}\mu\) with \(u-q+r<u\), putting an element strictly larger than
\(u-q\) into \(D_\mu\), in contradiction with \(\sup D_\mu=u-q\). Thus when
\(c\le u-q\) the admissible set is always empty, and its supremum is \(0\). If
\(c>u-q\), then \(u-q\in D_\mu\) because \(D_\mu\) is a down-set, and
\(D_\mu\cap[u-q,u]\) has supremum \(c\): indeed for every
\(d<c\) there is \(e\in D_\mu\) with \(d<e\le c\), and \(c\le u\). Hence the
admissible values \(u-q+a\) have supremum \(c\), so the admissible \(a\)'s have
supremum \(c-(u-q)=c+q-u\).
Therefore in all cases the supremum of the admissible \(a\)'s is
\[
\max(0,c+q-u)=c\odot q=\varphi_E(\mu)\odot q,
\]
so $\varphi_E(\mu\odot q)=\varphi_E(\mu)\odot q$.

\emph{Injectivity.} For a truncation-open up-set $E$,
\[
E(\varphi_E)=\{\mu:\varphi_E(\mu)>0\}
=\{\mu:\exists a>0,\ T_a\mu\in E\}=E .
\]

\emph{Surjectivity.} Given $\varphi$ satisfying $(\Frob_\odot)$ and $(\Mon)$,
put $E=\varphi^{-1}(C\setminus\{0\})$. As in Theorem~\ref{thm:luk}, an
all-zero multiset $\mu$ satisfies $\mu\odot0=\mu$, so $(\Frob_\odot)$ at
$q=0$ gives $\varphi(\mu)=0$. Hence $E$ contains no all-zero multiset. For
$a\in C$,
\[
\varphi(T_a\mu)=\varphi(\mu)\odot\neg a=\varphi(\mu)\ominus a,
\]
which is positive if and only if $a<\varphi(\mu)$ (in an MV-chain,
$x\ominus a=0$ exactly when $x\le a$). Hence, by ``no jumps from below''
and the convention $\sup\varnothing=0$,
\[
\varphi_E(\mu)=\sup\{a:\varphi(T_a\mu)>0\}
=\sup\{a:a<\varphi(\mu)\}=\varphi(\mu),
\]
the case $\varphi(\mu)=0$ giving the empty set and value $0$ on both sides.
Finally $E$ is truncation-open: it is an up-set by $(\Mon)$. If $\mu\in E$,
then $\varphi(\mu)>0$, and the no-jumps hypothesis
$\sup\{a\in C:a<\varphi(\mu)\}=\varphi(\mu)>0$ ensures that there exists
$a\in C\setminus\{0\}$ with $a<\varphi(\mu)$. For such an $a$,
$\varphi(T_a\mu)=\varphi(\mu)\ominus a>0$, so $T_a\mu\in E$. Conversely, if $T_a\mu\in E$ for some
$a>0$, then
\[
0<\varphi(T_a\mu)=\varphi(\mu)\odot\neg a\le\varphi(\mu),
\]
so $\mu\in E$. Thus $E=\{\mu:\exists a>0,\ T_a\mu\in E\}$.
\end{proof}

The hypothesis is the exact order-theoretic property used in the proof,
with \(C=[0,1]\) as the principal example. Finite chains have jumps at every
positive value and are treated separately in Theorem~\ref{thm:finite-mvchain}.

\begin{remark}\label{rem:nojumps}
The hypothesis is necessary for the stated $\sup$-based reconstruction formula.
A complete MV-chain may have a co-atom $\kappa<1$
with no element strictly between $\kappa$ and $1$. Then
$\sup\{a:a<1\}=\kappa<1$. More generally, at a positive value $v$ with an
immediate predecessor, the reconstruction loses one step: for the up-set
\(E=\varphi^{-1}(C\setminus\{0\})\) of a quantifier with
$\varphi(\mu)=v>0$, the admissible set for the reconstruction is
\(\{a\in C:T_a\mu\in E\}=\{a\in C:a<v\}\), whose supremum is the predecessor
of \(v\), not \(v\). Finite chains are of this type at every positive
value. They are not
covered by the single-up-set classification. Their normal form is
Theorem~\ref{thm:finite-mvchain} below, in which the up-set need not be
truncation-open and the reconstruction adds the least positive element
$\varepsilon$. A general complete chain with jumps would require a
successor-dependent shift. The finite and dense cases are the two extremes
treated here. Chang's algebra is not complete and therefore does not fall under
Theorem~\ref{thm:mvchain}. Its quantifiers are encoded by the level-set
encoding of Remark~\ref{rem:levelset-mv}. A finer analysis of chains with
jumps is left open.
\end{remark}

\begin{theorem}[Finite MV-chains]\label{thm:finite-mvchain}
Let $C$ be a finite MV-chain with least positive element $\varepsilon$. Then the map
\[
E\longmapsto \varphi_E^{\varepsilon}(\mu):=
\begin{cases}
\max\{a\in C:T_a\mu\in E\}+\varepsilon, & \mu\in E,\\
0, & \mu\notin E,
\end{cases}
\]
is a bijection between coefficientwise up-sets $E\subseteq\MSet(C)$
containing no all-zero multiset and satisfying the shift-saturation condition
\[
(\mathrm{FS})\qquad T_a\mu\in E\implies\mu\in E
\quad\text{for all }\mu\in\MSet(C),\ a\in C,
\]
and quantifiers $\varphi:\MSet(C)\to C$ satisfying
$(\Frob_\odot)$ and $(\Mon)$. The inverse is
$E(\varphi)=\varphi^{-1}(C\setminus\{0\})$.
\end{theorem}

We call such up-sets \emph{shift-saturated}. Notice that $(\mathrm{FS})$ is not
automatic from the up-set condition: under
the coefficientwise order the multiset $T_a\mu$ need not be below $\mu$, since
truncating entries can change multiplicities at different values.

\begin{proof}
We identify $C$ with the standard finite \L{}ukasiewicz chain
$\{0,\varepsilon,\dots,1\}$, $\varepsilon=1/N$
\cite[Chapter 3]{CDM}. Under this identification, negation is $1-a$, addition
by $\varepsilon$ is the successor operation on $\{a<1\}$, and all expressions
$a\pm b$ below are evaluated in this model before truncation.
Let $E$ be a coefficientwise up-set containing no all-zero multiset and
satisfying $(\mathrm{FS})$. For $\mu\in E$, the set
$\{a\in C:T_a\mu\in E\}$ is nonempty (it contains $0$) and finite, so its
maximum $m$ exists. Since $T_1\mu=\mathbf 0\notin E$, one has
$m\le1-\varepsilon$, hence $m+\varepsilon\in C$. Thus $\varphi_E^{\varepsilon}$ is well
defined.

\emph{$(\Mon)$.} If $\mu\le\nu$ and $\mu\in E$, then $\nu\in E$ because $E$ is
an up-set. Moreover $T_a\mu\le T_a\nu$ for every $a$, so the admissible set of
$\mu$ is contained in that of $\nu$. Hence
$\varphi_E^{\varepsilon}(\mu)\le\varphi_E^{\varepsilon}(\nu)$. If $\mu\notin E$, then
$\varphi_E^{\varepsilon}(\mu)=0\le\varphi_E^{\varepsilon}(\nu)$.

\emph{$(\Frob_\odot)$.} Let $q\in C$ and put $r=1-q$. Since
$\neg r=1-r=q$, we have $T_r\mu=\mu\odot\neg r=\mu\odot q$. If $\mu\notin E$, then $T_r\mu\notin E$ by the
contrapositive of $(\mathrm{FS})$. Hence both sides are $0$. If $\mu\in E$,
let $m=\max\{a:T_a\mu\in E\}$ and $v=m+\varepsilon=\varphi_E^{\varepsilon}(\mu)$. The
admissible set $\{a:T_a\mu\in E\}$ is a down-set of the finite chain: if
$b<a$ and $T_a\mu\in E$, then $T_a\mu=T_{a-b}(T_b\mu)$, so $(\mathrm{FS})$
gives $T_b\mu\in E$. It contains $0$ and has maximum $m$, hence equals
$[0,m]\cap C$. Thus $T_r\mu\in E$ iff $r\le m$. If $r\le m$, then, with the convention
$T_b\mu=\mathbf 0_{|\mu|}$ for $b\ge1$ (so terms with $a+r\ge1$ do not belong to the
following admissible set),
\[
\varphi_E^{\varepsilon}(T_r\mu)
=\max\{a\in C:T_{a+r}\mu\in E\}+\varepsilon
=(m-r)+\varepsilon
=v-r
=(v-r)^+,
\]
and if $r>m$, then $T_r\mu\notin E$ and, since $r,m\in C$ and $r>m$ imply
$r\ge m+\varepsilon=v$, we have $v-r\le0$, so both sides are $0$. Since
$\varphi_E^{\varepsilon}(\mu)\odot q=v\odot q=\max(0,v+q-1)=\max(0,v-r)=(v-r)^+$,
we obtain $\varphi_E^{\varepsilon}(\mu\odot q)=\varphi_E^{\varepsilon}(\mu)\odot q$.

\emph{Inverse.} Given $\varphi$ satisfying $(\Frob_\odot)$ and $(\Mon)$, put
$E=\varphi^{-1}(C\setminus\{0\})$. Then $E$ is an up-set by $(\Mon)$ and
contains no all-zero multiset: for an all-zero $\mu$, $(\Frob_\odot)$ at $q=0$
gives $\varphi(\mu)=0$. Moreover $E$ satisfies $(\mathrm{FS})$: if
$T_a\mu\in E$, then
\[
0<\varphi(T_a\mu)=\varphi(\mu)\odot\neg a,
\]
which forces $\varphi(\mu)>0$, so $\mu\in E$. For $\mu\in E$, set
$v=\varphi(\mu)>0$. By
$(\Frob_\odot)$,
\[
\varphi(T_a\mu)=\varphi(\mu\odot\neg a)=v\odot\neg a=(v-a)^+
\qquad(a\in C),
\]
where here \((v-a)^+\) denotes the finite-chain truncation \(v\odot\neg a\).
Thus $T_a\mu\in E$ iff
$a<v$, i.e.\ $a\le v-\varepsilon$. Hence the maximum is $v-\varepsilon$ and
$\varphi_E^{\varepsilon}(\mu)=v$. For $\mu\notin E$, both $\varphi(\mu)$ and
$\varphi_E^{\varepsilon}(\mu)$ are $0$. Thus $\varphi_E^{\varepsilon}=\varphi$.
Conversely, for a shift-saturated coefficientwise up-set $E$, the reconstructed
$\varphi_E^{\varepsilon}$ has $E(\varphi_E^{\varepsilon})=E$, because $\mu\in E$ iff
$\varphi_E^{\varepsilon}(\mu)>0$. Hence the two maps are inverse.
\end{proof}

\subsection{Level-set encoding}\label{subsec:levelset}

For a general MV-algebra the single up-set is replaced by the family of level
sets. No completeness hypothesis is needed. For a quantifier $\varphi$ and
$a\in A$ put
\[
E_a(\varphi):=\{\mu\in\MSet(A):\varphi(\mu)\ge a\}.
\]

\begin{remark}[Level-set decoding]\label{rem:levelset-mv}
Let $A$ be an MV-algebra, not necessarily complete. The assignment
$\varphi\mapsto(E_a(\varphi))_{a\in A}$ is a bijection between quantifiers
$\varphi:\MSet(A)\to A$ satisfying $(\Frob_\odot)$ and $(\Mon)$ and families
$(E_a)_{a\in A}$ of subsets of $\MSet(A)$ such that
\begin{enumerate}
\item[(LS1)] Each $E_a$ is an up-set under multiset inclusion.
\item[(LS2)] $a\le b$ implies $E_b\subseteq E_a$.
\item[(LS3)] For every $\mu$ the set $D_\mu=\{a\in A:\mu\in E_a\}$ is a
principal down-set of $A$.
\item[(LS4)] The map $\varphi(\mu):=\max D_\mu$ satisfies
$\varphi(\mu\odot q)=\varphi(\mu)\odot q$ for all $\mu,q$.
\end{enumerate}
The inverse is $\varphi(\mu)=\max D_\mu$. Indeed, given $\varphi$ the
conditions are immediate, while conversely (LS1)--(LS4) give
\((\Frob_\odot)\) directly, and (LS1) gives \((\Mon)\). The two assignments are
inverse because \(D_\mu\) is the principal down-set generated by its maximum.
\end{remark}

\subsection{Factorisation through ideals}\label{subsec:ideals}

The main structural theorem is that value-monotone quantifiers descend to every
ideal quotient. We first record the lattice identities used in the squeeze.

\begin{lemma}[The lattice identities of the squeeze]\label{lem:decomp}
For all $x,y$ in an MV-algebra $A$, with $a=x\wedge y$, $b=x\vee y$ and
$z=\lvert x-y\rvert=(x\ominus y)\vee(y\ominus x)$, one has
\[
b\ominus z=a,\qquad a\oplus z=b.
\]
Moreover $x\oplus(\neg x\odot y)=x\vee y$.
\end{lemma}

\begin{proof}
The last identity is the \L{}ukasiewicz absorption law, a standard consequence
of residuation and the lattice decomposition
$x\vee y=(x\wedge y)\oplus\lvert x-y\rvert$ \cite{CDM}. For
$a\oplus z=b$: since $x=a\oplus(x\ominus a)$ and
$x\ominus a=x\ominus(x\wedge y)=x\ominus y$, and symmetrically, we have
$x\le a\oplus z$ and $y\le a\oplus z$, whence $b\le a\oplus z$. Conversely,
$z\le(x\ominus a)\vee(y\ominus a)\le b\ominus a$ gives $a\oplus z\le b$, so
$a\oplus z=b$. For $b\ominus z=a$: this is the dual of the same identity under
$x\mapsto\neg x$ and $\oplus\mapsto\ominus$, since
$\neg b=\neg x\wedge\neg y$, $\neg a=\neg x\vee\neg y$ and
$\lvert\neg x-\neg y\rvert=z$. Applying $a\oplus z=b$ in the dual algebra gives
$b\ominus z=a$.
\end{proof}

\begin{theorem}[Factorisation through every ideal]\label{thm:factideal}
Let $A$ be an MV-algebra, $I$ an ideal, and $\pi:A\to A/I$ the quotient. Then
for every value-monotone $(\Frob_\odot)+(\Mon)$ quantifier $\varphi$ on $A$,
\[
\pi(\mu)=\pi(\nu)\ \Longrightarrow\ \pi(\varphi(\mu))=\pi(\varphi(\nu)).
\]
Consequently $\varphi$ induces a value-monotone $(\Frob_\odot)+(\Mon)$
quantifier $\varphi_I$ on $A/I$ by
$\varphi_I(\pi\mu):=\pi\varphi(\mu)$.
\end{theorem}

\begin{proof}
Throughout this proof, inequalities between multisets of the same cardinality
are in the dominance order $\le_{\mathrm{dom}}$. Value-monotonicity supplies
the monotonicity needed for these inequalities.

\emph{One entry.} Suppose $\nu$ is obtained from $\mu$ by replacing a single
entry $x$ by $y$ with $\pi(x)=\pi(y)$. Write $\mu=\{x\}\cup\omega$ and
$\nu=\{y\}\cup\omega$. Put $a=x\wedge y$, $b=x\vee y$ and
$z=\lvert x-y\rvert=(x\ominus y)\vee(y\ominus x)$. Since $\pi(x)=\pi(y)$, both
$x\ominus y$ and $y\ominus x$ lie in $I$, hence so does
$z=(x\ominus y)\vee(y\ominus x)$, because every ideal is closed under finite
joins (indeed \(u\vee v\le u\oplus v\)). Set $\mu_-=\{a\}\cup\omega$ and
$\mu_+=\{b\}\cup\omega$. From $a\le x,y\le b$ we get
$\mu_-\le_{\mathrm{dom}}\mu,\nu\le_{\mathrm{dom}}\mu_+$. By
Lemma~\ref{lem:decomp}, $b\ominus z=a$ and $a\oplus z=b$. Hence
\[
T_z\mu_+=\{a\}\cup(\omega\odot\neg z)\le_{\mathrm{dom}}\mu_- .
\]
By value-monotonicity,
$\varphi(T_z\mu_+)\le\varphi(\mu_-)\le\varphi(\mu_+)$, while by
$(\Frob_\odot)$ with $q=\neg z$,
\[
\varphi(T_z\mu_+)=\varphi(\mu_+\ominus z)
=\varphi(\mu_+)\ominus z .
\]
Since $\pi(z)=0$,
\[
\pi\varphi(T_z\mu_+)
=\pi\bigl(\varphi(\mu_+)\ominus z\bigr)
=\pi\varphi(\mu_+)\ominus\pi(z)
=\pi\varphi(\mu_+).
\]
Thus $\pi\varphi(\mu_+)\le\pi\varphi(\mu_-)\le\pi\varphi(\mu_+)$, so the three
are equal, and the squeeze
$\mu_-\le_{\mathrm{dom}}\mu,\nu\le_{\mathrm{dom}}\mu_+$ gives
$\pi\varphi(\mu)=\pi\varphi(\nu)$.

\emph{Several entries.} If $\pi(\mu)=\pi(\nu)$, pair the entries so that
$\pi(x_i)=\pi(y_i)$. Replacing the entries of $\mu$ by those of $\nu$ one at a
time gives a chain of multisets with constant $\pi$-image, and each step is the
one-entry case. Hence $\pi\varphi(\mu)=\pi\varphi(\nu)$.

\emph{The induced quantifier.} This is a map $\varphi_I$ on
$\pi(\MSet(A))$. It is well defined by the identity just proved. Since $\pi$ is
surjective, every multiset over $A/I$ is of the form $\pi(\mu)$, so
$\varphi_I$ is a quantifier on all of $\MSet(A/I)$. $(\Frob_\odot)$ passes to
$\varphi_I$ because $\pi$ is a surjective homomorphism,
\[
\varphi_I(\bar\mu\odot\bar q)=\pi\varphi(\mu\odot q)
=\pi(\varphi(\mu)\odot q)=\varphi_I(\bar\mu)\odot\bar q ,
\]
and $(\Mon)$ follows: if $\bar\mu\le\bar\nu$, write $\bar\nu=\bar\mu+\rho$, choose a lift $\mu$ of $\bar\mu$ and lifts of
the entries of $\rho$, and let $\nu$ be the union of these lifts. Then
$\mu\le\nu$ coefficientwise, $\pi(\mu)=\bar\mu$, $\pi(\nu)=\bar\nu$, and
therefore $\pi\varphi(\mu)\le\pi\varphi(\nu)$. For value-monotonicity, if
$\bar\mu\le_{\mathrm{dom}}\bar\nu$, choose representatives $\mu,\nu$ indexed so
that $\pi(\mu_i)=\bar\mu_i$, $\pi(\nu_i)=\bar\nu_i$ and
$\bar\mu_i\le\bar\nu_i$, and replace $\nu_i$ by $\nu_i\vee\mu_i$. The resulting
multiset $\nu'$ satisfies $\pi(\nu')=\bar\nu$ and
$\mu\le_{\mathrm{dom}}\nu'$, so
$\pi\varphi(\mu)\le\pi\varphi(\nu')=\pi\varphi(\nu)$.
\end{proof}

\subsection{Products, diagonal descriptions and the Boolean case}
\label{subsec:gluing}

Factorisation gives a strong structure theory in the semisimple case. We first
record the product decomposition, which is the exact sense in which quantifiers
on a direct product are coordinatewise.

\begin{theorem}[Product decomposition]\label{thm:product-mv}
Let $A=\prod_{i\in I}A_i$ be a direct product of MV-algebras, with projections
$\pi_i:A\to A_i$, and for $i\in I$ let $q^{(i)}\in A$ have $i$-th coordinate
$1$ and all other coordinates $0$. For $\nu\in\MSet(A_i)$ let
$\widehat\nu\in\MSet(A)$ be obtained by replacing each $y\in\nu$ by the element
whose $i$-th coordinate is $y$ and whose other coordinates are $0$. Then:
\begin{enumerate}
\item[(i)] if $\varphi$ is a $(\Frob_\odot)+(\Mon)$ quantifier on $A$, then
$\varphi_i(\nu):=\varphi(\widehat\nu)_i$ is a $(\Frob_\odot)+(\Mon)$
quantifier on $A_i$ and $\varphi(\mu)_i=\varphi_i(\pi_i\mu)$ for all $\mu$.
\item[(ii)] conversely, given $(\Frob_\odot)+(\Mon)$ quantifiers $\varphi_i$ on
the factors, the formula $\varphi(\mu)_i:=\varphi_i(\pi_i\mu)$ defines a
$(\Frob_\odot)+(\Mon)$ quantifier on $A$.
\end{enumerate}
These constructions are inverse, so quantifiers on $A$ correspond bijectively
to families $(\varphi_i)_{i\in I}$ of quantifiers on the factors.
\end{theorem}

\begin{proof}
(i) The element $q^{(i)}$ has coordinate $1$ at $i$ and $0$ elsewhere, and
$\mu\odot q^{(i)}=\widehat{\pi_i\mu}$. Hence, by $(\Frob_\odot)$,
\[
\varphi(\mu)_i=(\varphi(\mu)\odot q^{(i)})_i
=\varphi(\mu\odot q^{(i)})_i
=\varphi(\widehat{\pi_i\mu})_i
=\varphi_i(\pi_i\mu).
\]
For $(\Frob_\odot)$ of $\varphi_i$, let $q\in A_i$ and let $\tilde q\in A$ have
$i$-th coordinate $q$ and other coordinates $0$. Then
$\widehat{\nu\odot q}=\widehat\nu\odot\tilde q$, so
\[
\varphi_i(\nu\odot q)=\varphi(\widehat{\nu\odot q})_i
=(\varphi(\widehat\nu)\odot\tilde q)_i
=\varphi_i(\nu)\odot q,
\]
and $(\Mon)$ is immediate from $(\Mon)$ of $\varphi$.

(ii) For $(\Frob_\odot)$,
\[
\varphi(\mu\odot q)_i=\varphi_i(\pi_i(\mu\odot q))
=\varphi_i(\pi_i\mu\odot q_i)
=\varphi_i(\pi_i\mu)\odot q_i
=\varphi(\mu)_i\odot q_i,
\]
and $(\Mon)$ follows from $(\Mon)$ of the $\varphi_i$. The two constructions
are inverse because $\pi_i(\widehat\nu)=\nu$.
\end{proof}

\begin{corollary}[Finite MV-algebras]\label{cor:finite-mv}
Every finite MV-algebra is a finite direct product of finite chains. Hence its
$(\Frob_\odot)+(\Mon)$ quantifiers are exactly the coordinatewise families of
quantifiers on the finite-chain factors, classified by the shift-saturated
up-sets of Theorem~\ref{thm:finite-mvchain}.
\end{corollary}

\begin{proof}
By the structure theorem for finite MV-algebras, every finite MV-algebra is
semisimple and its maximal ideals are pairwise comaximal. The Chinese remainder
theorem therefore gives a decomposition into a finite direct product of simple
finite MV-algebras, and the simple finite MV-algebras are exactly the finite
\L{}ukasiewicz chains \cite[Chapter~3]{CDM}. Apply
Theorem~\ref{thm:product-mv} and Theorem~\ref{thm:finite-mvchain} to each
factor.
\end{proof}

\begin{lemma}[Order reflection and dominance]\label{lem:order-reflection}
Let $h:A\to B$ be an injective MV-algebra homomorphism (in particular, an
injective lattice homomorphism). Then $h$ reflects order: for all $x,y\in A$,
$h(x)\le h(y)$ implies $x\le y$. Moreover, every quotient homomorphism
$\pi:A\to A/I$ preserves the fixed-cardinality dominance order: if
$\mu,\nu\in\MSet_n(A)$ and $\mu\le_{\mathrm{dom}}\nu$, then
$\pi(\mu)\le_{\mathrm{dom}}\pi(\nu)$.
\end{lemma}

\begin{proof}
Since $h$ preserves joins, $h(x)\le h(y)$ gives $h(x\vee y)=h(y)$. Injectivity
yields $x\vee y=y$, hence $x\le y$. For the second assertion, write the entries
of $\mu$ and $\nu$ in a pairing with $\mu_i\le\nu_i$ for every $i$. Since $\pi$
is monotone, $\pi(\mu_i)\le\pi(\nu_i)$ for every $i$, and the same pairing shows
$\pi(\mu)\le_{\mathrm{dom}}\pi(\nu)$.
\end{proof}

\begin{remark}[Semisimple diagonal description]\label{rem:gluing}
Let $A$ be a semisimple MV-algebra, with maximal spectrum $\mathrm{Max}(A)$.
For $M\in\mathrm{Max}(A)$ let $\pi_M:A\to A/M$ be the quotient. Then
value-monotone $(\Frob_\odot)+(\Mon)$ quantifiers on $A$ correspond, via
$\Phi_M(\pi_M\mu):=\pi_M(\varphi(\mu))$, to families
$(\Phi_M)_{M\in\mathrm{Max}(A)}$ of value-monotone
$(\Frob_\odot)+(\Mon)$ quantifiers on the chains
$A/M$ whose threads $(\Phi_M(\pi_M\mu))_M$ lie in the image of $A$ in
$\prod_M A/M$ for every $\mu$. Indeed, well-definedness of each $\Phi_M$ is
Theorem~\ref{thm:factideal}, and conversely a compatible family of such
admissible quantifiers reconstructs
$\varphi(\mu)$ as the unique preimage of its thread. The law \((\Frob_\odot)\) and
monotonicity follow coordinatewise, using injectivity of the diagonal map. For
value-monotonicity, let $\mu\le_{\mathrm{dom}}\nu$ on a fixed layer. By
Lemma~\ref{lem:order-reflection}, every quotient projection preserves
dominance, so $\pi_M(\mu)\le_{\mathrm{dom}}\pi_M(\nu)$ and hence
\(\Phi_M(\pi_M\mu)\le\Phi_M(\pi_M\nu)\) for every $M$. Since the diagonal map
is an injective lattice homomorphism, it reflects the coordinatewise order by
Lemma~\ref{lem:order-reflection}, giving $\varphi(\mu)\le\varphi(\nu)$.
\end{remark}

\begin{remark}[Scope of the diagonal description]\label{rem:gluing-scope}
The compatibility condition in Remark~\ref{rem:gluing} says exactly that every
thread lies in the diagonal image of $A$. The quotients $A/M$ are simple
subalgebras of \([0,1]\) and need not be complete or satisfy the no-jumps
hypothesis, so Theorem~\ref{thm:mvchain} need not apply to them. Factor
classifications are available for finite chains and for dense complete chains,
but the general simple case is left open.
\end{remark}

\begin{corollary}[Value-monotone finite-chain quantifiers]\label{cor:valuemon-finite}
Let \(C\) be a finite MV-chain and let \(E\) be a coefficientwise up-set as in
Theorem~\ref{thm:finite-mvchain}. Then \(\varphi_E^\varepsilon\) is value-monotone
if and only if \(E\) is also an up-set for the dominance order on each
fixed-cardinality layer \(\MSet_n(C)\).
\end{corollary}

\begin{proof}
If \(\mu\le_{\mathrm{dom}}\nu\) and \(\mu\in E\), then \(\nu\in E\) by the
dominance up-set condition, and for every \(a\) with \(T_a\mu\in E\) one has
\(T_a\mu\le_{\mathrm{dom}}T_a\nu\), so \(T_a\nu\in E\). Taking maxima gives
\(\varphi_E^\varepsilon(\mu)\le\varphi_E^\varepsilon(\nu)\). Conversely, suppose that
\(E\) is not a dominance up-set on some layer \(\MSet_n(C)\). Then there are
\(\mu,\nu\in\MSet_n(C)\) with \(\mu\le_{\mathrm{dom}}\nu\), \(\mu\in E\), and
\(\nu\notin E\). Hence
\(\varphi_E^\varepsilon(\mu)>0=\varphi_E^\varepsilon(\nu)\), contradicting
value-monotonicity.
\end{proof}

\begin{corollary}[Value-monotone quantifiers on finite MV-algebras]
\label{cor:valuemon-finite-mv}
Let $A$ be a finite MV-algebra. Under the product decomposition
$A\cong\prod_{i=1}^r A_i$ into finite MV-chains, the value-monotone
$(\Frob_\odot)+(\Mon)$ quantifiers on $A$ correspond bijectively to families
of value-monotone $(\Frob_\odot)+(\Mon)$ quantifiers on the factors $A_i$.
Equivalently, they correspond to families of coefficientwise up-sets $E_i\subseteq\MSet(A_i)$
excluding all-zero multisets, satisfying $(\mathrm{FS})$, and also being
dominance up-sets on every fixed-cardinality layer of $\MSet(A_i)$.
\end{corollary}

\begin{proof}
Let $A=\prod_i A_i$ and write $\varphi$ in the coordinatewise form of
Theorem~\ref{thm:product-mv}. We first show that $\varphi$ is value-monotone
if and only if every $\varphi_i$ is value-monotone.

Suppose $\varphi$ is value-monotone. If $\nu,\nu'\in\MSet_n(A_i)$ satisfy
$\nu\le_{\mathrm{dom}}\nu'$, then the coordinate embeddings
$\widehat{\nu},\widehat{\nu'}\in\MSet_n(A)$ satisfy
$\widehat{\nu}\le_{\mathrm{dom}}\widehat{\nu'}$ entrywise. Hence
\[
\varphi_i(\nu)=\varphi(\widehat{\nu})_i
\le\varphi(\widehat{\nu'})_i=\varphi_i(\nu').
\]
Conversely, if every $\varphi_i$ is value-monotone and
$\mu\le_{\mathrm{dom}}\nu$ on a layer of $\MSet(A)$, then the projections
satisfy $\pi_i\mu\le_{\mathrm{dom}}\pi_i\nu$ for every $i$, and therefore
\[
\varphi(\mu)_i=\varphi_i(\pi_i\mu)
\le\varphi_i(\pi_i\nu)=\varphi(\nu)_i
\]
for every $i$, so $\varphi(\mu)\le\varphi(\nu)$.

The asserted classification now follows by applying
Theorem~\ref{thm:finite-mvchain} and
Corollary~\ref{cor:valuemon-finite} to each finite-chain factor.
\end{proof}

The Boolean case is the most concrete instance.

\begin{corollary}[Boolean algebras]\label{cor:boolean-mv}
Let $B$ be a Boolean algebra, with set of ultrafilters
$\mathrm{Ult}(B)$. Then value-monotone $(\Frob_\wedge)+(\Mon)$ quantifiers on
$B$ correspond to compatible families
$(k_{\mathfrak m})_{\mathfrak m\in\mathrm{Ult}(B)}$ of non-increasing functions
$k_{\mathfrak m}:\mathbb N\to\mathbb N_{\ge1}\cup\{\infty\}$ satisfying
\[
k_{\mathfrak m}(m_0-1)\le k_{\mathfrak m}(m_0)+1\qquad(m_0\ge1),
\]
where $\infty$ is the top element and $\infty+1=\infty$. When
$k_{\mathfrak m}(m_0)=\infty$ the inequality is automatic, whereas the case
$k_{\mathfrak m}(m_0-1)=\infty$ with $k_{\mathfrak m}(m_0)$ finite is excluded,
via
\[
\varphi(\mu)_{\mathfrak m}
=\bigl[\,m_1^{(\mathfrak m)}\ge k_{\mathfrak m}(m_0^{(\mathfrak m)})\,\bigr],
\qquad
m_1^{(\mathfrak m)}=\#\{x\in\mu:x_{\mathfrak m}=1\},\quad
m_0^{(\mathfrak m)}=\#\{x\in\mu:x_{\mathfrak m}=0\}.
\]
Here \(x_{\mathfrak m}\in\{0,1\}\) denotes the image of \(x\) under the quotient
map \(B\to B/\mathfrak m\cong2\) (equivalently, membership in the corresponding
ultrafilter). Compatibility is the diagonal-image condition of Remark~\ref{rem:gluing},
and since $\odot=\wedge$ on a Boolean algebra, the two equivariance laws
coincide. For a finite Boolean algebra $B\cong2^n$ the diagonal-image compatibility
condition is automatic, so quantifiers are exactly $n$-tuples of such threshold
functions satisfying the displayed inequality.
\end{corollary}

\begin{proof}
A Boolean algebra is a semisimple MV-algebra with $\odot=\wedge$ and
$\oplus=\vee$. Its maximal quotients are the two-element algebras
$B/\mathfrak m\cong2$, and maximal ideals correspond to the complements of
ultrafilters. On
$2$ the classification is Theorem~\ref{thm:bool}, giving a non-increasing
threshold function $k_{\mathfrak m}$. The value-monotonicity of the quantifier on
$2$ is equivalent to the displayed inequality: on a fixed cardinality,
increasing $m_1$ by one and decreasing $m_0$ by one must not lower the value,
which fails exactly when $k_{\mathfrak m}(m_0)$ is finite and
$k_{\mathfrak m}(m_0-1)>k_{\mathfrak m}(m_0)+1$ (including the case
$k_{\mathfrak m}(m_0-1)=\infty$).
Remark~\ref{rem:gluing} now gives the
compatible families. Value-monotonicity is also preserved: the quotient maps
$B\to2$ preserve dominance, and the injective diagonal lattice homomorphism
$B\hookrightarrow\prod_{\mathfrak m}2$ reflects order by
Lemma~\ref{lem:order-reflection}. For a finite Boolean algebra the diagonal map
$B\to\prod_{\mathfrak m}2$ is an isomorphism, so every family is compatible.
\end{proof}

\begin{remark}[Necessity and the prime spectrum]\label{rem:necessity-prime}
The displayed condition is necessary. On $B=2$, the choice $k(0)=3$,
$k(1)=1$ violates it and gives the non-value-monotone quantifier
$\varphi(\{1,0\})=1$, $\varphi(\{1,1\})=0$, although $\{1,0\}\le_{\mathrm{dom}}\{1,1\}$.

Finally, without semisimplicity the maximal spectrum is replaced by the prime
spectrum. The radical-valued component is not treated here.
\end{remark}

\begin{remark}[Prime-spectrum diagonal description]\label{rem:primespec-mv}
Let $A$ be an MV-algebra and $\mathrm{Spec}(A)$ its set of proper prime ideals.
The assignment
\[
\varphi\longmapsto(\varphi_{\mathfrak p})_{\mathfrak p\in\mathrm{Spec}(A)},
\qquad
\varphi_{\mathfrak p}(\pi_{\mathfrak p}\mu):=\pi_{\mathfrak p}\varphi(\mu),
\]
sends value-monotone $(\Frob_\odot)+(\Mon)$ quantifiers on $A$ injectively to
families of value-monotone $(\Frob_\odot)+(\Mon)$ quantifiers on the chains
$A/\mathfrak p$, and its
image consists exactly of those families whose threads lie in the diagonal
image of $A$ in the subdirect representation
$A\hookrightarrow\prod_{\mathfrak p}A/\mathfrak p$ \cite{CDM} for every
multiset $\mu$. This follows directly from Theorem~\ref{thm:factideal} and
injectivity of the diagonal map: the coefficient maps preserve dominance, and
the injective diagonal lattice homomorphism reflects the coordinatewise order
by Lemma~\ref{lem:order-reflection}, so value-monotonicity is preserved in both
directions.
\end{remark}

\section{The quantifier frame}\label{sec:logic}

In this section we give the frame formulation over the standard interval: the
admissible \L{}ukasiewicz quantifiers form a frame isomorphic to the frame of
admissible up-sets. The inverse formulas are recorded explicitly below.

\begin{definition}[Quantifier frame]\label{def:qframe}
Let $\Omega$ be a complete bounded chain carrying $\circ\in\{\wedge,\odot\}$,
and assume that for every $q\in\Omega$ the translation $x\mapsto x\circ q$
preserves arbitrary suprema and nonempty infima. When
$\circ=\odot$, assume in addition that $\Omega$ is a complete MV-chain (with
its negation and residuation), as are $[0,1]$ and every finite \L{}ukasiewicz
chain. Let $\mathcal Q_\circ(\Omega)$ be the set of quantifiers
$\varphi:\MSet(\Omega)\to\Omega$ satisfying $(\Mon)$ and $(\Frob_\circ)$,
ordered pointwise: $\varphi\le\psi$ iff $\varphi(\mu)\le\psi(\mu)$ for every
$\mu$.
\end{definition}

\begin{lemma}[Pointwise completeness]\label{lem:qframe}
Under the hypotheses of Definition~\ref{def:qframe}, $\mathcal Q_\circ(\Omega)$ is a complete
lattice. Arbitrary pointwise infima and suprema of nonempty families of
admissible quantifiers are admissible. The top is
$\varphi^\vee(\mu)=\max\supp(\mu)$ and the bottom is
$\varphi^\perp\equiv0$.
\end{lemma}

\begin{proof}
Let $(\varphi_i)_{i\in I}$ be a nonempty family in $\mathcal Q_\circ(\Omega)$
and put $\varphi=\bigvee_i\varphi_i$. For every $\mu$ and $q$,
\[
\varphi(\mu\circ q)
=\sup_i\varphi_i(\mu\circ q)
=\sup_i\bigl(\varphi_i(\mu)\circ q\bigr)
=\Bigl(\sup_i\varphi_i(\mu)\Bigr)\circ q
=\varphi(\mu)\circ q,
\]
because $x\mapsto x\circ q$ is monotone and preserves suprema in a chain (for
$\circ=\wedge$ this is $\sup_i(x_i\wedge q)=(\sup_i x_i)\wedge q$, while for
$\circ=\odot$ it is $\sup_i(x_i\odot q)=(\sup_i x_i)\odot q$: writing
$C=\Gamma(G,u)$ additively, $x\odot q=\max(0,x+q-u)$, and truncation at $0$
commutes with nonempty suprema and infima). Pointwise infima are dual, using
the assumed preservation of nonempty infima by translations. Monotonicity is
immediate from the pointwise definition. The top
$\max\supp$ and the bottom $0$ are admissible: $\max\supp$ is the order
statistic $x_{(1)}$ and $0$ is the constant quantifier, and both satisfy the two
axioms. For $\wedge$, let $q=\max\supp\mu$. Then $\mu\wedge q=\mu$, so
$(\Frob_\wedge)$ gives
$\varphi(\mu)=\varphi(\mu\wedge q)=\varphi(\mu)\wedge q\le q=\max\supp\mu$.
Thus $\max\supp$ is the largest admissible quantifier. For $\odot$ in a
complete MV-chain, the strict law at $q=0$ first forces every all-zero
multiset to have value $0$. If $m=\max\supp\mu$, then
\[
\mu\odot\neg m=\mathbf 0_n,
\]
where $n$ is the cardinality of $\mu$ and $\mathbf 0_n$ is the all-zero
multiset of that cardinality, so \((\Frob_\odot)\) gives
\[
0=\varphi(\mu\odot\neg m)=\varphi(\mu)\odot\neg m,
\]
which in an MV-chain implies $\varphi(\mu)\le m=\max\supp\mu$. Hence
$\max\supp$ is again the largest admissible quantifier. Since $0$ is the
smallest, the lattice is complete.
\end{proof}

\begin{theorem}[Frame formulation of the Łukasiewicz bijection]\label{thm:qframe}
Let $\mathcal E_\odot([0,1])$ be the set of
truncation-open up-sets $E\subseteq\MSet([0,1])$ containing no all-zero
multiset, ordered by inclusion, and put
\[
E_\exists:=\{\mu\in\MSet([0,1]):\max\supp(\mu)>0\},
\]
the set of multisets with at least one positive entry. Then
$\mathcal E_\odot([0,1])$ is a frame and
\[
E:\mathcal Q_\odot([0,1])\longrightarrow\mathcal E_\odot([0,1]),\qquad
E(\varphi)=\varphi^{-1}((0,1])
\]
is a frame isomorphism.
\end{theorem}

Here and below $E$ without argument denotes a generic truncation-open up-set,
while $E(\varphi)$ denotes the up-set associated with $\varphi$.

\begin{proof}
Theorem~\ref{thm:luk} gives that $E(\varphi)$ is a truncation-open
up-set containing no all-zero multiset and that $\varphi\mapsto E(\varphi)$ is a
bijection with inverse $E\mapsto\varphi_E$. The family
$\mathcal E_\odot([0,1])$ is closed under arbitrary unions and finite
intersections: unions of up-sets are up-sets, and a union of truncation-open
sets is truncation-open. Finite intersections of up-sets are up-sets, and if
$\mu\in E\cap F$, then $T_a\mu\in E$ and $T_b\mu\in F$ for some $a,b>0$. Put
$c=\min(a,b)$. Then $T_c\mu\in E$: this is immediate if $c=a$, while if
$c<a$, then
\[
T_{a-c}(T_c\mu)=T_a\mu\in E,
\]
so the reverse direction of truncation-openness gives $T_c\mu\in E$. The same
argument applies to $F$, and hence $T_c\mu\in E\cap F$. Conversely, if
$T_c\mu\in E\cap F$ for some $c>0$, then applying the equivalence defining
truncation-openness in each of $E$ and $F$ to the witness $c>0$ gives
$\mu\in E$ and $\mu\in F$, hence $\mu\in E\cap F$. Thus $\mathcal E_\odot([0,1])$ is a
subposet of the power-set Boolean algebra closed under arbitrary unions and
finite intersections (with its own top $E_\exists$ and bottom $\varnothing$),
hence a frame with the induced order. The bijection
preserves arbitrary joins:
\[
\mu\in E\Bigl(\bigvee_i\varphi_i\Bigr)
\iff
\Bigl(\bigvee_i\varphi_i\Bigr)(\mu)>0
\iff
\exists i\ \varphi_i(\mu)>0
\iff
\mu\in\bigcup_i E(\varphi_i),
\]
and finite meets:
\[
\mu\in E(\varphi\wedge\psi)
\iff
\min(\varphi(\mu),\psi(\mu))>0
\iff
\mu\in E(\varphi)\cap E(\psi).
\]
The empty join is $E(0)=\varnothing$ and the empty meet is
$E(\varphi^\vee)$ with $\varphi^\vee(\mu)=\max\supp(\mu)$, which is the top of
$\mathcal E_\odot([0,1])$. So $E$ is a frame isomorphism.
\end{proof}

\begin{proposition}[Threshold-family duality]\label{prop:qframe-wedge}
Let $C$ be a finite chain as in Theorem~\ref{thm:chain}. The map
$\varphi\mapsto(k_a)$ of that theorem is an order-reversing
bijection onto the poset of threshold families extracted in that theorem,
ordered pointwise. Hence it is a dual isomorphism of complete lattices: it
interchanges pointwise joins of quantifiers with pointwise meets of threshold
families, and pointwise meets with pointwise joins. In particular
$\mathcal Q_\wedge(C)$ is a frame and the threshold-family poset is a coframe.
\end{proposition}

\begin{proof}
Let $k^\varphi$ and $k^{\varphi'}$ be the extracted families. For fixed $a$
and $\nu$, the admissible set $\{m:\varphi(\nu+m\delta_a)\ge a\}$ is upward
closed, so $\varphi\le\varphi'$ iff every admissible $m$ for $\varphi$ is
admissible for $\varphi'$, i.e.\
$k_a^\varphi(\nu)\ge k_a^{\varphi'}(\nu)$. Thus the bijection is
order-reversing. Let $(k^{(i)})_{i\in I}$ be a nonempty family of extracted
families and define, for fixed $a$ and $\nu$, the pointwise maximum and minimum
in $\mathbb N_{\ge0}\cup\{\infty\}$ by
\[
K_a(\nu)=\max_i k_a^{(i)}(\nu),\qquad L_a(\nu)=\min_i k_a^{(i)}(\nu).
\]
here $\max$ is the supremum (possibly $\infty$) and $\min$ is the infimum,
which is attained because $\mathbb N_{\ge0}\cup\{\infty\}$ is well-ordered (at $a=0$ one has $k_0\equiv0$). Put
$S_i(\mu)=S_{k^{(i)}}(\mu)$ and $m=\mu([a,1])$, $\nu=\mu|_{[0,a)}$. By
definition of $S$, for every $\mu$,
\[
S_K(\mu)=\bigcap_i S_i(\mu),\qquad S_L(\mu)=\bigcup_i S_i(\mu).
\]
Indeed, $m\ge\max_i k_a^{(i)}(\nu)$ iff $m\ge k_a^{(i)}(\nu)$ for every $i$,
and, since the minimum is attained, $m\ge\min_i k_a^{(i)}(\nu)$ iff
$m\ge k_a^{(i)}(\nu)$ for some $i$. Because $C$ is finite, every down-set
$S_i(\mu)\subseteq C$ containing $0$ is of the form $[0,c_i(\mu)]\cap C$ with
$c_i(\mu)\in C$. Hence
\[
S_K(\mu)=[0,\min_i c_i(\mu)]\cap C,\qquad
S_L(\mu)=[0,\max_i c_i(\mu)]\cap C,
\]
where the minimum and maximum exist because all $c_i(\mu)$ lie in the finite
chain $C$. Thus $K$ and $L$ are again extracted families. Moreover, using
$S_\varphi(\mu)=[0,\varphi(\mu)]$ (level-set lemma),
\[
S_K(\mu)=\bigcap_i[0,\varphi_i(\mu)]
=[0,\min_i\varphi_i(\mu)],\qquad
S_L(\mu)=\bigcup_i[0,\varphi_i(\mu)]
=[0,\max_i\varphi_i(\mu)],
\]
so $K$ is the extracted family of the pointwise meet $\bigwedge_i\varphi_i$ and
$L$ is the extracted family of the pointwise join $\bigvee_i\varphi_i$. In
particular the class of extracted families is closed under arbitrary nonempty
pointwise maxima and minima. The empty operations in the poset are given by its
bottom and top elements, not by pointwise empty operations.

It remains to justify the frame/coframe assertion. By Lemma~\ref{lem:qframe},
$\mathcal Q_\wedge(C)$ is a complete lattice. Since $C$ is a finite chain, it
is a frame, and so is the product $C^{\MSet(C)}$ (frames are closed under
products, see, e.g., \cite{Johnstone}). The set $\mathcal Q_\wedge(C)$ is
closed in $C^{\MSet(C)}$ under arbitrary pointwise joins and binary pointwise
meets (Lemma~\ref{lem:qframe}). Its own top $\max\supp$ is the identity for
binary meet (the product top is the constant function $1$, which need not lie
in $\mathcal Q_\wedge(C)$). Hence arbitrary joins and binary meets computed in
$\mathcal Q_\wedge(C)$ coincide with those in the product frame. Therefore
binary meets distribute over arbitrary joins in $\mathcal Q_\wedge(C)$. The
empty meet is the top and distributes trivially. Thus
$\mathcal Q_\wedge(C)$ is a frame. The order-reversing bijection onto the
threshold-family poset is consequently a dual isomorphism of complete
lattices, and the threshold-family poset is a coframe.
\end{proof}

\begin{remark}[Inverse formulas]\label{rem:logic-complete}
Let $\mathcal Q_\odot([0,1])$ and $\mathcal E_\odot([0,1])$ be as in
Theorem~\ref{thm:qframe}. The assignments
$\Phi(\varphi)=\varphi^{-1}((0,1])$ and
$\Psi(E)(\mu)=\sup\{a\in[0,1]:T_a\mu\in E\}$ are the mutually inverse
bijections of Theorem~\ref{thm:luk}.
\end{remark}

\begin{corollary}[Generation by basic quantifiers]\label{cor:basic}
Every admissible \L{}ukasiewicz quantifier is a join, in the frame
$\mathcal Q_\odot([0,1])$, of \emph{basic} quantifiers
$\varphi_{B_{a,\mu}}$, where $a\in[0,1)$, $\mu$ is not an all-zero
multiset, and
\[
B_{a,\mu}=\{\nu\in\MSet([0,1]):\exists b>0,\ T_{a+b}\nu\ge\mu\}
\]
(with the convention $T_c\nu=\mathbf 0_{|\nu|}$ for $c\ge1$) is a truncation-open
up-set containing no all-zero multiset. The parameter $a\in[0,1)$ is retained
because the truncation-openness verification works uniformly in $a$. The
generation argument below uses only the subfamily with $a=0$.
\end{corollary}

\begin{proof}
For $a\in[0,1)$ and every multiset $\mu$ that is not all-zero, $B_{a,\mu}$ is an up-set by
construction: if $\nu\le\nu'$ and $T_{a+b}\nu\ge\mu$, then
$T_{a+b}\nu'\ge T_{a+b}\nu\ge\mu$. It excludes the all-zero multiset because
$T_{a+b}\mathbf 0=\mathbf 0\not\ge\mu$ for every $b>0$.

To check truncation-openness, note first that
$T_r(T_c\nu)=T_{r+c}\nu$ for $r,c\ge0$ (with the stated convention). If
$\nu\in B_{a,\mu}$, choose $b>0$ with $T_{a+b}\nu\ge\mu$. For $0<c<b$ put
$d=b-c>0$. Then
\[
T_{a+d}(T_c\nu)=T_{a+d+c}\nu=T_{a+b}\nu\ge\mu,
\]
so $T_c\nu\in B_{a,\mu}$. Conversely, if $T_c\nu\in B_{a,\mu}$ for some
$c>0$, then there is $d>0$ with
$T_{a+d}(T_c\nu)=T_{a+d+c}\nu\ge\mu$. Setting $b=c+d>0$ gives
$\nu\in B_{a,\mu}$. Hence
$B_{a,\mu}=\{\nu:\exists c>0,\ T_c\nu\in B_{a,\mu}\}$.

Finally, let $E$ be a truncation-open up-set and let $\nu\in E$. Choose
$b>0$ with $T_b\nu\in E$ and put $\mu=T_b\nu$. Then $\mu$ is not all-zero
because $E$ contains no all-zero multiset, and
$\nu\in B_{0,\mu}$ because $T_b\nu=\mu\ge\mu$. Moreover
$B_{0,\mu}\subseteq E$: if $\nu'\in B_{0,\mu}$, there is $d>0$ with
$T_d\nu'\ge\mu=T_b\nu\in E$. The up-set property gives $T_d\nu'\in E$, and
truncation-openness of $E$ gives $\nu'\in E$. Therefore every
truncation-open up-set $E$ is the union of the basic up-sets $B_{0,\mu}$
contained in it (with the empty union for $E=\varnothing$), and under the
frame isomorphism of Theorem~\ref{thm:qframe} this union becomes a join of
the corresponding basic quantifiers.
\end{proof}

\section{Discussion: scope and open problems}\label{sec:discussion}

\subsection{Summary and open problems}\label{subsec:open}

The classification results are the Boolean and finite-chain threshold forms,
the Łukasiewicz up-set classification, the finite MV-chain normal form, and
the ideal-quotient factorisation. General simple, perfect, and mixed
MV-algebras remain outside the present classification.

\begin{enumerate}
\item[(O1)] \emph{Polyadic relations.} The extension of the classification to
natural operations on \(n\)-ary relations, rather than on families of unary
predicates, lies outside the present framework and would require a separate
relation-based theory.
\item[(O2)] \emph{Quantale-valued and infinitary quantifiers.} Replacing the
truth-value chain by a commutative quantale, or the finite multiset by a
measure or distribution, is a natural extension of the frame formulation of
\S\ref{sec:logic}.
\item[(O3)] \emph{Compatible families on the prime spectrum.} Characterise the
families $(\Phi_{\mathfrak p})$ in Remark~\ref{rem:primespec-mv} whose threads
lie in $A$ for every multiset, i.e.\ give an intrinsic description of the
compatibility condition in the prime-spectrum encoding.
\item[(O4)] \emph{Chains with jumps and perfect MV-algebras.} The single-up-set
description is a no-jump phenomenon. A successor-dependent normal form for
general complete MV-chains and an intrinsic description of the radical-valued
component remain to be developed.
\end{enumerate}

The column-based reading is the support-invariant quotient of
Proposition~\ref{prop:support}: a family-based, column-local variant inspired
by Mostowski's generalized quantifiers. The multiset framework retains cardinality
information and connects to aggregation operator theory
\cite{Yager,Sugeno,FMR,GMMP,BPC}, where non-degenerate symmetric Choquet
integrals (and, more generally, subnormalized weighted ordered statistics with
nonnegative weights summing to at most $1$) fall outside the lattice and
\L{}ukasiewicz classes by Proposition~\ref{prop:nochoquet}. These quantifiers
should not be confused with
the monadic quantifiers of monadic MV-algebras \cite{Rutledge,Rasiowa}, which
are adjoints to substitution in a fixed algebra and do not count occurrences.

\appendix
\section{Notation index}\label{sec:notation}

For the reader's convenience we collect the notation used throughout (all items
are defined in the text at the indicated place).
\begin{itemize}
\item $\MSet(\Omega)$: finitely supported multisets over the truth-value
algebra $\Omega$ (Section~\ref{sec:prelim}). $\MSet_n(\Omega)$: multisets
with exactly $n$ entries.
\item $(\Mon)$: multiset monotonicity (Definition~\ref{def:mon}). $(\Frob_\circ)$:
truth-value equivariance (Definition~\ref{def:frob}). $\mu\le_{\mathrm{dom}}\nu$:
dominance order (Definition~\ref{def:valuemon}). $\delta_x$: the one-element
multiset at $x$ (Section~\ref{sec:prelim}).
\item $T_a\mu=\mu\odot(1-a)$: the shift of $\mu$ down by $a$
(Section~\ref{sec:luk}). On a general MV-algebra,
$T_a\mu=\mu\odot\neg a$ (Section~\ref{subsec:mvprelim}).
\item $S(\mu)$, $k_a$: the admissible set and thresholds of
Definition~\ref{def:cont} and Proposition~\ref{prop:interval}.
\item $E(\varphi)=\varphi^{-1}((0,1])$: the truncation-open up-set associated
with a \L{}ukasiewicz quantifier (Section~\ref{sec:luk}). The symbol $E$ alone
denotes a generic up-set, whereas $E(\varphi)$ is the associated up-set of
$\varphi$.
\item $E_a(\varphi)=\{\mu:\varphi(\mu)\ge a\}$: level sets
(Section~\ref{subsec:levelset}). Conditions (LS1)--(LS4) are those of
Remark~\ref{rem:levelset-mv}.
\item $\varphi_E^\varepsilon$: the finite-chain reconstruction of
Theorem~\ref{thm:finite-mvchain}. $B_{a,\mu}$: the basic truncation-open
up-sets of Corollary~\ref{cor:basic}.
\item $x_{(1)}\ge\cdots\ge x_{(n)}$: decreasing rearrangement (order
statistics) of a multiset (Section~\ref{sec:luk}). We set
$x_{(k)}(\mu)=0$ when $|\mu|<k$.
\end{itemize}

\end{document}